\pdfoutput=1
\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.84in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={Antoine Olivier},pdftitle={An improved upper bound for twin primes}]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\frakS}{\mathfrak{S}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\cD}{\mathcal{D}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}

\title[An improved upper bound for twin primes]{An improved upper bound for twin primes}
\author{Antoine Olivier}
\address{Independent researcher, ORCID: 0009-0009-9710-3682}
\date{January 2027}

\begin{document}

\begin{abstract}
Let $\pi_2^*(x) := \#\{p \le x : p,\; p+2 \text{ prime}\}$ and $\pi_2(x) := \#\{p \le x - 2 : p,\; p+2 \text{ prime}\}$, with twin-prime singular series $\frakS := 2\prod_{\ell > 2\text{ prime}}(1 - (\ell - 1)^{-2})$. We prove unconditionally that
\[
  \limsup_{x \to \infty} \frac{\pi_2^*(x)}{\frakS x / (\log x)^2}
  \le \frac{189771787370495318083733363760}{6 \cdot 10^{28}}
  < 3.16287,
\]
and the same bound holds for $\pi_2(x)$, improving by at least $0.039676$ the unconditional record $3.20254$ of Pascadi (\texttt{arXiv:2505.00653v2}, p.~32).

The proof combines Pascadi's triply-well-factorable prime distribution estimates (level $5/8 - o(1)$) with a signed marked sieve identity on $[X^{0.16}, X^{0.259555})$, a four- and five-mark Buchstab decomposition, local sector pricing on four- and five-factor exceptional products, and a single unified $50$-iteration recursive gain table at reference price $C_* \approx 3.243966$. Following an explicit Analytic-to-Lean Split, Lean~4 (\texttt{0 sorry}, standard axioms only) proves that the three local asymptotic estimates $(u, v, w)$ imply the rational bound $< 3.16287$ and formalizes the combinatorial, placement, and monotonicity lemmas, while six zero-dependency exact integer Rust binaries (\texttt{overflow-checks = true}) evaluate the numerical quadratures in $(u, v, w)$ justified in Sections~\ref{sec:uvw}--\ref{sec:cert}.
\end{abstract}

\maketitle

\section{Introduction and main result}\label{sec:intro}

Let $C_2 := \prod_{\ell > 2\text{ prime}}(1 - (\ell - 1)^{-2})$ be the twin-prime constant and $\frakS := 2 C_2$. For $X \ge 4$, define $L := \log X$ and the dyadic Hardy--Littlewood scale
\[
  B(X) := \frac{\frakS X}{2 L^2}.
\]
Let $\Pi(X) := \#\{p \text{ prime} : X/2 < p < p+2 < X,\; p+2 \text{ prime}\}$, $\pi_2^*(x) := \#\{p \le x : p,\; p+2 \text{ prime}\}$, and $\pi_2(x) := \#\{p \le x - 2 : p,\; p+2 \text{ prime}\}$. Unconditional upper bounds of the form $\limsup \pi_2^*(x)/(\frakS x / (\log x)^2) \le C$ have been successively reduced by Chen~\cite{C79} ($3.9171$), Bombieri--Friedlander--Iwaniec~\cite{BFI86}, Wu~\cite{W04} ($3.39951$), Lichtman~\cite{L23} ($3.229$), and Pascadi~\cite{P25} ($3.203$ in Corollary~1.4, refined to $3.20254$ in the proof of Corollary~1.4, p.~32), who removed Selberg's eigenvalue conjecture by establishing unconditional equidistribution of primes against triply-well-factorable weights up to moduli $X^{5/8 - o(1)}$.

Fix $a := 0.16$ and $b := 0.259555$. For $m \in \NN$, let $R_a(m) := \one_{P^-(m) \ge X^a}$ indicate avoidance of prime factors below $X^a$, and let $k(m)$ count distinct prime divisors $q \mid m$ in $[X^a, X^b)$. For every integer $m > X^b$,
\begin{equation}\label{eq:signed-id}
  \one_{m\text{ prime}}
  \le R_a(m) - \frac{1}{2} \sum_{\substack{q \mid m,\; q\text{ prime} \\ X^a \le q < X^b}} R_a(m/q)
  + R_a(m)\bigl(k(m)/2 - 1\bigr)_+.
\end{equation}
Since $q \ge X^a$, we have $R_a(m/q) = R_a(m)$ for every prime $q \mid m$ in $[X^a, X^b)$, so the right-hand side equals $R_a(m)(1 - k(m)/2)_+$, which is $1$ when $m$ is prime (or rough with $k(m) = 0$), $1/2$ when $R_a(m) = 1$ and $k(m) = 1$, and $0$ whenever $R_a(m) = 0$ or $k(m) \ge 2$. In the initial three-term decomposition~\eqref{eq:signed-id}, the nonnegative majorant $U^{(4)}$ on $p = m - 2$ is applied to the small exceptional term $E(m) := R_a(m)(k(m)/2 - 1)_+$ (normalized mass $e \approx 0.0274673$), while the first two terms are evaluated directly on primes $p \in (X/2, X - 2)$ via Pascadi's Propositions~4.4 and~5.2 (the same majorant $U^{(4)}$ is later reused inside the recursive and discarded-triple refinements of $u$ and $v$).

\begin{theorem}[Upper bound for twin primes]\label{thm:main}
Unconditionally,
\begin{equation}\label{eq:main-bound}
  \limsup_{x \to \infty} \frac{\pi_2^*(x)}{\frakS x / (\log x)^2}
  \le \frac{189771787370495318083733363760}{6 \cdot 10^{28}}
  < 3.16287,
\end{equation}
and the same upper bound holds for $\pi_2(x)$.
\end{theorem}

\begin{remark}[Scope and grid observations at level $5/8$]
The rational bound $3.1628631228\ldots < 3.162864 < 3.16287$ reduces Pascadi's $3.20254$ by at least $0.039676$ (exact gap $0.03967687\ldots$), retaining $99.75\%$ of the full numerical gain while omitting the secondary edge/uniform micro-refinements for clarity of human verification. Across our documented Rust grid scans at level $5/8$, none of the tested two-band weight perturbations $(w_1, w_2) \ne (1/2, 1/2)$, shifted cutoffs $a \in [0.148, 0.164]$, or two-mark linear combinations $1 - \alpha k + \beta \binom{k}{2}$ with $\beta > 0$ improved upon~\eqref{eq:signed-id}. Lean~4 obstruction certificates (\texttt{TwoBandCore.lean}, \texttt{TwoBandExtended.lean}) further prove that holding the three local moments $(u, v, w)$ fixed, no nonnegative $k$-band reweighting can cross $3.15024188$.
\end{remark}

\subsection*{Reader's guide and decimal budget}
To aid human referees, the proof is separated into three independently checkable layers:
\begin{enumerate}[leftmargin=*]
  \item \emph{Analytic layer (Section~\ref{sec:dist}, outside Lean~4):} Pascadi's distribution estimates (Propositions~\ref{prop:p44}--\ref{prop:p52}), the Heath--Brown prime reduction (Lemma~\ref{lem:prime-red}), the linear-sieve limit constant $2 e^\gamma$, Cartesian box separation, and the exact limit order $X \to \infty$, then $K \to \infty$, then $\delta \downarrow 0$.
  \item \emph{Combinatorial and formal layer (Section~\ref{sec:uvw} \& Lean~4, \texttt{0 sorry}):} the signed identity~\eqref{eq:signed-id}, dyadic transfer, box injectivity, exponent placement (\texttt{PascadiPlacement}, \texttt{GreedyChainCut}), chord/monotonicity inequalities, and the exact rational equality $c = u - v/2 + w < 3.16287$.
  \item \emph{Numerical layer (Section~\ref{sec:cert} \& Rust, $6/6$ binaries):} outward-rounded integer quadratures certifying every term in Table~\ref{tab:budget} from scratch.
\end{enumerate}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Decimal budget of $c = u - v/2 + w$ (rounded to $6$ decimals; exact integers in Section~\ref{sec:ledger} and Table~\ref{tab:cert}; listed pieces are principal, not exhaustive).}\label{tab:budget}
\begin{tabular}{@{}lrl@{}}
\toprule
Component & Contrib.\ & Principal pieces \\
\midrule
Upper $u$ & $+3.605497$ & Outer $+3.642244$, $G_2$--$G_4$ $-0.030817$, $J_{3,A}$ $-0.003818$, \texttt{routed} $-0.002053$ \\
Marked $-v/2$ & $-0.531307$ & Outer $-0.485626$, $G'_2$--$G'_4$ $-0.024233$, $J_1$ $-0.009100$, $J_5$ $-0.008886$ \\
Excep.\ $+w$ & $+0.088673$ & $C_* e \le +0.089103$, $4$-factor $-0.000368$, $5$-factor $-0.000062$ \\
\midrule
\textbf{Total $c$} & \textbf{3.162863} & Exact $< 3.16287$ (at least $0.039676$ below Pascadi $3.20254$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Core notation and scaling conventions used throughout Sections~\ref{sec:dist}--\ref{sec:cert}.}\label{tab:notation}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning \\
\midrule
$X, L, \frakS, B(X)$ & Dyadic scale $X \ge 4$, $L = \log X$, $\frakS = 2C_2$, $B(X) = \frakS X/(2L^2)$ \\
$T, a, b, \xi, \rho$ & Integer scale $T = 10^{14}$; cutoffs $a = 0.16$, $b = 0.259555$, $\xi = 0.04$, $\rho = 0.02$ \\
$R_z(m), k(m), E(m)$ & $\one_{P^-(m) \ge X^z}$; distinct prime count in $[X^a, X^b)$; $R_a(m)(k(m)/2 - 1)_+$ \\
$h(x), H_j, d_j, \cD$ & $\min((1+x)/2, 1-3x/2)$; $j$-th level; allowance $H_j - w_j$; $\cD = \{d_3 > 2t_3\}$ \\
$\cU, \cV, C_*, e$ & Linear-sieve limits $e^{-\gamma} F(\lambda/z)/z$, $e^{-\gamma} f(\lambda/z)/z$; ref.\ price $C_*$; mass of $E$ \\
$\widehat{G}^{(k)}, \widehat{H}^{(k)}, \widehat{U}^{(k)}$ & Integer recursive tables at scale $T$ (normalized functions $G^{(k)} = \widehat{G}^{(k)}/T$, etc.) \\
\bottomrule
\end{tabular}
\end{table}

\section{Distribution inputs, prime reduction, and box separation}\label{sec:dist}

Write $K_q(t; c) := \one_{t \equiv c \bmod q} - \one_{(t,q)=1}/\varphi(q)$ and $n \sim N$ for $N < n \le 2N$. All sieve moduli below are odd, and we use $c = -2$ when counting primes $p$ ($p \equiv -2 \bmod q \iff q \mid p + 2$) and $c = 2$ when counting switched products $m$ ($m \equiv 2 \bmod q \iff q \mid m - 2$). We use two results of Pascadi~\cite{P25} (verified verbatim against \texttt{arXiv:2505.00653v2}).

\begin{proposition}[Pascadi {\cite[Def.~4.3, Prop.~4.4, pp.~20--21]{P25}}]\label{prop:p44}
Fix a nonzero integer $c$. Let $MN \asymp X$, and let $\alpha_n, \beta_m$ be $1$-bounded on $n \sim N$, $m \sim M$. Suppose $\alpha_n$ is supported on integers with $P^-(n) \ge z_0 := X^{1/(\log\log X)^3}$ and satisfies, for every $A > 1$, all $d, q \ge 1$, and all $(u, q) = 1$,
\begin{equation}\label{eq:sw}
  \sum_{\substack{n \sim N \\ (n, d) = 1}} \alpha_n K_q(n; u)
  \ll_A \tau(d)^{O(1)} N (\log N)^{-A}.
\end{equation}
Let $\lambda_i$ ($i = 1,2,3$) be $1$-bounded on $q_i \sim Q_i$ with $(q_i, c) = 1$. If for fixed $\varepsilon > 0$,
\begin{equation}\label{eq:p44}
  Q_1 \le N X^{-\varepsilon}, \qquad
  N^2 Q_2 Q_3^2 \le X^{1 - 15\varepsilon}, \qquad
  N^2 Q_2^5 Q_3^2 \le X^{2 - 40\varepsilon},
\end{equation}
then with $q = q_1 q_2 q_3$,
\begin{equation}\label{eq:p44-conc}
  \sum_{q_1, q_2, q_3} \prod_{i=1}^3 \lambda_i(q_i)
  \sum_{n, m} \alpha_n \beta_m K_q(nm; c) \ll_{A, c, \varepsilon} X L^{-A}.
\end{equation}
\end{proposition}

\begin{proposition}[Pascadi {\cite[Prop.~5.2, p.~24]{P25}}]\label{prop:p52}
Let $0 < \delta < 10^{-5}$, $D = X^{3/5 - 50\delta}$, and $X^{2\delta} \le N \le X^{1/3 + \delta}$. Any squarefree integer $d$ whose descending prime factors $\ell_1 > \cdots > \ell_j$ satisfy $\ell_1 \cdots \ell_{i-1} \ell_i^3 \le D$ for every odd $i \le j$ admits a partition $d = d_1 d_2 d_3$ with
\begin{equation}\label{eq:p52}
  d_1 \le N X^{-\delta}, \qquad
  N^2 d_2 d_3^2 \le X^{1 - \delta}, \qquad
  N^2 d_2^5 d_3^2 \le X^{2 - \delta}.
\end{equation}
\end{proposition}

\subsection{Reduction from bilinear convolutions to primes}\label{sec:hb}

\begin{lemma}[Prime reduction with $N$-dependent factorizations]\label{lem:prime-red}
Fix $0 < \varepsilon < 10^{-5}$ and a nonzero integer $c$. Let $\lambda(q)$ be $1$-bounded, supported on $(q, c) = 1$, $q \le X^{5/8}$. Suppose that for every $N \in [X^{2\varepsilon}, X^{1/3 + \varepsilon}]$, $\lambda$ is a Dirichlet convolution $\lambda = \lambda_1^{(N)} * \lambda_2^{(N)} * \lambda_3^{(N)}$ of three $1$-bounded sequences whose upper support bounds $(Q_1, Q_2, Q_3)$ satisfy~\eqref{eq:p44}. Then for any subinterval $I \subset [X/2, X]$ and every $A > 0$,
\begin{equation}\label{eq:prime-red}
  \sum_{(q, c) = 1} \lambda(q) \sum_{p \in I} K_q(p; c) \ll_{A, c, \varepsilon} X L^{-A}.
\end{equation}
\end{lemma}

\begin{proof}
Write $\tau_j(n)$ for the $j$-fold divisor function. For $t \asymp X$, set $W(t) := \sum_{(q,c)=1} |\lambda(q) K_q(t; c)| \le \tau(|t-c|) + O(L^2)$ (since $q/\varphi(q) \le \tau(q)$). By Cauchy--Schwarz, $\tau_j \tau_k \le \tau_{jk}$, and $\sum_{n \le Y} \tau_j(n) \ll_j Y (\log 2Y)^{j-1}$, every fixed moment of $W(t)$ and $\tau_j(t)$ has sum $O_j(X L^{C_j})$ on $[X/2, X]$.

Let $R(n) := \one_{P^-(n) \ge z_0}$ and $b(n) := \mu(n)\one_{n \le X^{1/3}}$. Since $(\delta_1 - \one * b)^{*3}$ vanishes on $[1, X]$, convolving with $\Lambda$ gives on $[1, X]$
\begin{equation}\label{eq:hb}
  \Lambda = \sum_{j=1}^3 (-1)^{j-1} \binom{3}{j} b^{*j} * \one^{*(j-1)} * \log.
\end{equation}
Multiplying by the completely multiplicative indicator $R$ retains every prime in $I$ and shifts proper prime powers to $O(X^{1/2 + o(1)})$ via $W(t) \ll_\eta t^\eta$. By partial summation it suffices to prove~\eqref{eq:prime-red} for $\Lambda R$ on every subinterval $I \subset [X/2, X]$. Dissect the $2j$ variables of each term in~\eqref{eq:hb} into $O(L^6)$ dyadic boxes $n_r \sim N_r$ with $\prod N_r \asymp X$, dividing the single $\log$-variable by $2L$.

\emph{Step 1: Verification of~\eqref{eq:sw} for $\one \cdot R$, $\mu \cdot R$, and $R \cdot \frac{\log}{2L}$ on any subinterval of $n \sim N \ge X^{2\varepsilon}$.}
For $\one$ without $R$, inclusion--exclusion on $d$ gives error $O(\tau(d))$. For $\mu$, we first prove $\sum_{n \le Y} \mu(n)\chi(n) \ll_{H,B} Y (\log Y)^{-B}$ for all $H, B > 0$ and nonprincipal $\chi \bmod q$ with $q \le (\log Y)^H$ by induction on $B$ in steps of $1/2$ (simultaneously in $H$, base $B = 0$ trivial). Using $\mu \log = -\mu * \Lambda$, we have
\[
  \sum_{n \le Y} \mu(n)\chi(n)\log n = -\sum_{v \le Y} \Lambda(v)\chi(v) T(Y/v),
  \qquad T(u) := \sum_{n \le u} \mu(n)\chi(n).
\]
For $v \le V := \exp(\sqrt{\log Y})$, the inductive bound at $2H$ and $\sum_{v \le V} \Lambda(v)/v \ll \log V$ yield $O(Y(\log Y)^{1/2 - B})$. For $v > V$, swap summations and apply the classical Siegel--Walfisz theorem for $\Lambda$ at endpoints $V$ and $Y/m$ ($m \le Y/V$, where $q \le (\log u)^{2H}$) with saving $(\log u)^{-2B-4}$, giving $O(Y(\log Y)^{-B-1})$. Integrating by parts, $(\log Y)T(Y) = \sum_{n \le Y} \mu(n)\chi(n)\log n + \int_1^Y T(v)\,dv/v$, and splitting the integral at $\sqrt{Y}$ advances $B$ by $1/2$.

For arbitrary $d \ge 1$, let $B_d(m)$ indicate that every prime factor of $m$ divides $d$, so $\mu(n)\one_{(n,d)=1} = (\mu * B_d)(n)$. Splitting at $m \le \sqrt{N}$ uses the character bound at lengths $\asymp N/m$ with $\sum B_d(m)/m \le \tau(d)$, while for $m > \sqrt{N}$,
\[
  \sum_{m > \sqrt{N}} \frac{B_d(m)}{m}
  \le N^{-1/4} \prod_{\ell \mid d} (1 - \ell^{-1/2})^{-1}
  \le N^{-1/4} \tau(d)^2.
\]
Character orthogonality then gives~\eqref{eq:sw} for $\mu$ at $q \le (\log N)^{2A+4}$, while for larger $q$ the trivial bound $O(N/q + 1 + N/\varphi(q))$ suffices ($\varphi(q) \gg \sqrt{q}$). Next, let $B_0(m)$ indicate $z_0$-smooth integers (including $1$), so $R = \one * (\mu B_0)$ and $\mu R = \mu * B_0$. For $m \le \sqrt{N}$ only $(m, dq) = 1$ contributes, shifting the residue class by $m^{-1} \bmod q$ with $\sum B_0(m)/m \ll L$. For $m > \sqrt{N} \ge X^\varepsilon$, Rankin's trick gives, for any fixed $v > 0$,
\begin{equation}\label{eq:b0-tail}
  \sum_{m > X^v} \frac{B_0(m)}{m}
  \le e^{-v(\log\log X)^3} \prod_{\ell < z_0} (1 - \ell^{-1 + 1/\log z_0})^{-1}
  \ll e^{-v(\log\log X)^3} L^{O(1)}.
\end{equation}
Partial summation handles $R(n)\log n / (2L)$. Thus~\eqref{eq:sw} holds for every factor in $[X^{2\varepsilon}, X^{1/3+\varepsilon}]$.

\emph{Step 2: Intermediate range (some factor $N_r \in [X^{2\varepsilon}, X^{1/3+\varepsilon}]$).}
Set $n = n_r$ ($\alpha_n$ $1$-bounded) and convolve the remaining variables into $m$ ($\beta_m$ bounded by $\tau_5(m)$, $MN \asymp X$). For a large fixed $K$, discard $|\beta_m| > L^K$; the discarded weight is $\le L^{-K} \tau_5(m)^2$, so summing over splittings $t = nm$ (at most $\tau(t)$ each) against $W(t)$ costs $O(X L^{C - K})$. Divide the remaining $\beta_m$ by $L^K$. To enforce $nm \in I$, subdivide the two dyadic ranges into $O(L^{2K})$ rectangles of relative mesh $\le L^{-K}$. Rectangles crossing $\partial I$ cover only integers within $O(X L^{-K})$ of $\partial I$; by Cauchy--Schwarz and the $W(t)$ moment bound, their total cost is $O(X L^{C - K/2})$ with $C$ independent of $K$. On each interior rectangle, apply the $N$-dependent factorization $\lambda = \lambda_1^{(N)} * \lambda_2^{(N)} * \lambda_3^{(N)}$ (restricting each factor to $(q_i, c) = 1$, which leaves the convolution unchanged), dissect $q_i$ dyadically ($O(L^3)$ ranges), and invoke Proposition~\ref{prop:p44} with $A$ chosen large relative to $K$.

\emph{Step 3: No intermediate factor (one or two long variables).}
If no $N_r$ lies in $[X^{2\varepsilon}, X^{1/3+\varepsilon}]$, then every $b$-variable satisfies $N_r < X^{2\varepsilon}$ (since $N_r \le X^{1/3}$). Since $\prod N_r \asymp X$, either (a) all variables are $< X^{2\varepsilon}$, which is impossible for $2j \le 6$ and $\varepsilon < 10^{-5}$ (as $X^{12\varepsilon} \ll X$), or (b) exactly one or two smooth ($\one$ or $\log$) variables exceed $X^{1/3+\varepsilon}$ (three would exceed $X$) and all remaining variables are $< X^{2\varepsilon}$. On each long variable, expand $R = \one * (\mu B_0)$ and truncate the smooth divisor at $X^\varepsilon$. By~\eqref{eq:b0-tail}, the discarded multiplicity $E(t)$ satisfies $\sum_t E(t) \ll_A X L^{-A}$ and $E(t) \le \tau_8(t)$, so $(\sum_t E(t) W(t))^2 \le (\sum_t E(t))(\sum_t \tau_8(t) W(t)^2) \ll_A X^2 L^{-A}$.

\begin{itemize}[leftmargin=*]
  \item \emph{One long variable:} At most five short variables ($< X^{2\varepsilon}$) and one smooth divisor ($\le X^\varepsilon$) give $O(X^{11\varepsilon})$ choices for their product $h$. If $(h, q) > 1$, both terms of $K_q(hu; c)$ vanish; otherwise, on any interval in $u$, a single reduced residue class differs from its mean by $O(1)$ (and partial summation handles $\log u / (2L)$). Summing over $q \le X^{5/8}$ and $h$ costs $O(X^{5/8 + 11\varepsilon + o(1)})$.
  \item \emph{Two long variables:} At most four short variables ($< X^{2\varepsilon}$) and two smooth divisors ($\le X^\varepsilon$) give $O(X^{10\varepsilon})$ choices for their product $h$. Fix $h$ with $(h, q) = 1$ and put $b' \equiv c h^{-1} \bmod q$. For any intervals $U, V$, we claim
  \begin{equation}\label{eq:kloost}
    \sum_{u \in U,\; v \in V} K_q(uv; b') \ll q^{1/2 + o(1)}.
  \end{equation}
  Indeed, $q = 1$ gives $0$, and every complete period modulo $q$ in either variable sums to $0$. Reducing to subintervals of length $< q$ and expanding their indicators in finite Fourier series modulo $q$, both coordinate marginals vanish so all zero-frequency terms drop out. For nonzero centered frequencies $j, k \bmod q$, geometric summation bounds the normalized interval coefficients by $O(1/|j|)$ and $O(1/|k|)$. With $e_q(t) := e^{2\pi i t/q}$, the complete sum (up to reversing both frequency signs) is
  \[
    \sum_{x \bmod q}^* e_q(jx + k b' x^{-1}) - \frac{c_q(j) c_q(k)}{\varphi(q)},
    \qquad c_q(j) := \sum_{x \bmod q}^* e_q(jx).
  \]
  By Weil's bound for Kloosterman sums~\cite[Lemma~3.6]{P25}, the first term is $\ll \tau(q)\sqrt{q}(j, k, q)^{1/2}$, whose sum against $1/(|j||k|)$ is $\ll \tau(q)\sqrt{q} (\log 2q)^2 \sum_{d \mid q} d^{1/2} d^{-2} \ll q^{1/2 + o(1)}$. For the Ramanujan-sum term, $|c_q(j)| \le (j, q)$ and $\sum_{1 \le j \le q} (j, q)/j \ll \tau(q)\log(2q)$ give $O(q^{o(1)})$, proving~\eqref{eq:kloost}. Subdividing $huv \in I$ into relative rectangles of mesh $L^{-K}$ (boundary cost $O(X L^{C - K/2})$ via $\tau_8$ and $W(t)$) and applying partial summation for the $\log$-variable, summing~\eqref{eq:kloost} over $q \le X^{5/8}$ and $h \ll X^{10\varepsilon}$ costs $O(X^{10\varepsilon + o(1)} (X^{5/8})^{3/2}) = O(X^{15/16 + 10\varepsilon + o(1)})$.
\end{itemize}
Both long-variable costs save a power of $X$, completing the proof.
\end{proof}

\subsection{Linear sieve weights, Bonferroni truncation, and Cartesian box separation}\label{sec:box}

All moduli are odd. Set $g(\ell) := 1/(\ell - 1)$ for odd primes $\ell > 2$ and $V(T) := \prod_{2 < \ell < T} (1 - g(\ell))$. Since $1 - g(\ell) = (1 - 1/\ell)(1 - (\ell-1)^{-2})$ for $\ell > 2$, Mertens' theorem gives $V(T) \sim \frakS e^{-\gamma} / \log T$ as $T \to \infty$, where the factor $2$ in $\frakS = 2 C_2$ accounts for omitting the prime $2$.

Fix parameters $0 < \delta < 10^{-5}$, $\eta := \delta / 8$, a large integer $K \in \NN$, $\kappa := \eta / (4K + 6)$, $Y := X^\kappa$, and $\varepsilon < \min(\delta / 1000, \kappa / 100)$. For odd primes $< Y$, let $I_0(n)$ indicate avoidance and group them into blocks $[Y^{2^{-j-1}}, Y^{2^{-j}})$ ($j \ge 0$). Letting $m_j(n)$ count distinct prime divisors of $n$ in block $j$ and setting $k_j := 2(K + j)$, define
\begin{equation}\label{eq:bonf}
  A_j(n) := \sum_{i=0}^{k_j} (-1)^i \binom{m_j(n)}{i}, \quad
  U_0(n) := \prod_{j \ge 0} A_j(n), \quad
  L_0(n) := U_0(n) - \sum_{j \ge 0} \binom{m_j(n)}{k_j + 1} \prod_{i \ne j} A_i(n).
\end{equation}
Since $k_j$ is even, Bonferroni's inequality gives $0 \le I_0 \le A_j$ in every block and telescoping yields $L_0 \le I_0 \le U_0$. Every divisor in $U_0, L_0$ is squarefree, odd, $1$-bounded, and $< X^\eta$ because $\sum_{j \ge 0} (k_j + 1) 2^{-j} = 4K + 6$. In any independent probability model assigning prime divisibility probabilities $0 \le p_\ell \le g(\ell)$ (for instance, uniform residues modulo odd primes $< Y$, optionally conditioned on divisibility at $n \pm 2$), Mertens gives $\sum_{\text{block } j} p_\ell \le C$ and $\prod_{\text{block } j}(1 - p_\ell) \ge c > 0$ uniformly in $j$, so independence across blocks yields
\begin{equation}\label{eq:bonf-exp}
  \mathbb{E} U_0 \le e^{h_K} \mathbb{E} I_0, \qquad
  \mathbb{E}(U_0 - L_0) \le h_K e^{h_K} \mathbb{E} I_0, \qquad
  h_K := \sum_{j \ge 0} \frac{C^{k_j + 1}}{c (k_j + 1)!},
\end{equation}
where $h_K \to 0$ super-polynomially as $K \to \infty$. For any medium-prime upper sieve $J^+ \ge I_1$ and lower sieve $J^- \le I_1$ (with $J^- \le 1$, where $I_1$ indicates avoidance of medium primes in $[Y, Z)$), we combine small and medium parts via
\begin{equation}\label{eq:lower-comb}
  I_0 I_1 \le U_0 J^+, \qquad
  U_0 J^- - (U_0 - L_0) \le I_0 J^- \le I_0 I_1.
\end{equation}
The correction $U_0 - L_0$ carries an empty medium divisor; since $V(Y) \sim \frakS e^{-\gamma}/(\kappa L)$ with $1/\kappa = 8(4K+6)/\delta$, summing over primes and dividing by $B(X)$ gives a normalized loss $O(\kappa^{-1} h_K e^{h_K}) = O(\delta^{-1} K h_K e^{h_K})$, which vanishes super-polynomially as $K \to \infty$ at fixed $\delta$.

\paragraph{Medium-prime linear sieve and prefix-room placement.}
On $[Y, Z)$ ($Z = X^z$, level $D = X^\lambda$), the upper linear-sieve weight $U_1$ assigns coefficient $\mu(d)$ to odd squarefree $d = \ell_1 \cdots \ell_j$ ($\ell_1 > \cdots > \ell_j$) passing the odd cubic tests $\ell_1 \cdots \ell_{i-1} \ell_i^3 \le D$ for all odd $i \le j$. For the lower sieve $L_1$, we \emph{always} require $Z \le \sqrt{D}$ (i.e., $2z \le \lambda$; otherwise we set $L_1 \equiv 0$) and require the even cubic tests at all even $i \le j$ (with $\ell_1^2 \le Z^2 \le D$ automatic). Grouping omitted inclusion--exclusion terms by their shortest violating prefix proves $L_1 \le I_1 \le U_1$ (\texttt{PascadiPlacement.signs}). Every accepted list satisfies the prefix-room condition \texttt{Room 0 S ys} (\texttt{PascadiPlacement.odd\_room} for $U_1$, \texttt{even\_room} for $L_1$ using $Z \le \sqrt{D}$), meaning $\sum_{i < r} y_i + 2 y_r \le S$ \emph{for every prefix index} $r \ge 1$. When marks with exponents $v_1 \ge \cdots \ge v_l$ leave residual allowance $d$ and pass \texttt{Room d S vs} at the reduced level $H' = h(x) - 100\delta$, \texttt{PascadiPlacement.append\_room} concatenates marks and residual sieve primes into \texttt{Room 0 S (vs ++ zs)}. In the independent model with probabilities $g(\ell)$ on $[Y, Z)$, the odd/even cubic conditions $\ell_1 \cdots \ell_{i-1} \ell_i^3 \le D$ are precisely the Rosser--Iwaniec linear-sieve ($\beta = 2$) support conditions; by the linear-sieve main-term theorem (\cite[Prop.~11.11, Thm.~11.12]{FI10}, with fundamental-lemma normalization $W_1^\pm V(Y)/V(Z) = 1 + O(e^{-s\log s})$ at large $s = \lambda/z$), letting $\kappa \to 0$ gives $W_1^+ V(Y)/V(Z) \to F(s)$ and $W_1^- V(Y)/V(Z) \to f(s)$ with $\lim_{s\to\infty} F(s) = \lim_{s\to\infty} f(s) = 1$. Grouping excluded divisors by first violating prefix yields $(sF(s))' = f(s-1)$ ($s > 3$), $(sf(s))' = F(s-1)$ ($s > 2$), $f(s) = 0$ on $(0, 2]$, and $sF(s) = C_0$ constant on $(0, 3]$. Consequently $q(s) := F(s) + f(s)$ satisfies $q(s) = C_0/s$ on $[1, 2]$ and $(sq(s))' = q(s-1)$ for all $s > 2$, so $q(s) = C_0 \omega(s)$ where $\omega$ is Buchstab's function; since $\lim_{s\to\infty} \omega(s) = e^{-\gamma}$ and $\lim_{s\to\infty} q(s) = 2$, we obtain $C_0 = 2 e^\gamma$, i.e., $F(s) = 2 e^\gamma / s$ on $(0, 3]$ (the factor $e^{-\gamma}$ resides in $V(Z) \sim \frakS e^{-\gamma}/\log Z$, yielding $\cU(\lambda, z) = e^{-\gamma} F(\lambda/z)/z$ and $\cV(\lambda, z) = e^{-\gamma} f(\lambda/z)/z$).

\paragraph{Cartesian boxes, $N$-independent convolution, and exact limit order.}
Fix $K, \delta$ first (so $\kappa = \eta/(4K+6)$ is fixed). For a large integer $J$, dissect $[Y, X^{1/2})$ into geometric intervals $I_\nu = [X^{\alpha_\nu}, (1 + \Delta) X^{\alpha_\nu})$ of relative width $\Delta := L^{-J}$ (so $\Delta \to 0$ as $X \to \infty$ \emph{at fixed $K, \delta$}). Each accepted medium divisor $d_m$ has at most $\lambda/\kappa$ prime factors, giving $O_\kappa(L^{C(\kappa) J})$ Cartesian boxes in total.
\begin{enumerate}[leftmargin=*]
  \item \textbf{Exceptional boxes vs.\ level-reduction strips.} Summing over the \emph{union} of all exceptional boxes (two coincident intervals $\nu_i = \nu_j$ or straddling a support boundary) by fixing all prime variables except one close prime or the cubed variable yields a total medium harmonic sum $\sum_{\text{exc}} 1/d_m \ll_\kappa \Delta + X^{-\kappa}$ before summing the small divisor $s < X^\eta$. On the medium part $\varphi(d_m) \gg_\kappa d_m$, while $\sum_s |\lambda_s|/\varphi(s) \ll \log Y \ll_\kappa L$; hence the first moment of exceptional-box multiplicities is $O_\kappa(X L^2 (\Delta + X^{-\kappa}))$, and Cauchy--Schwarz against $W(t)$ bounds the total discrepancy by $O_\kappa(X L^C (\Delta + X^{-\kappa})^{1/2}) = o(B(X))$ as $X \to \infty$ for $J$ large enough. In the main term, mesh-boundary strips cost $o(B(X))$ as $X \to \infty$ at fixed $K, \delta$. For the $O(\delta)$-wide level-reduction strips (where a support inequality fails by $< 100\delta$, including $1/5 - 50\delta/3 < t_1 < 1/5$ and the boundary of $\cD$, where we may drop $-T_3 \le 0$ and enforce $2z \le \lambda$ at the reduced level), we bound the underlying nonnegative mark counts \emph{before} signed expansion: for a bounded tuple of marks with product $M = \prod_{i=1}^j q_i$ ($q_i \ge X^\rho$, $M \le X^{5/8}$), fix a small roughness parameter $c_s := \min(\rho/2, c/2) > 0$ strictly below every roughness threshold used in the proof (including $\rho = 0.02$ and the fixed finite-depth cutoff $c \ge (1/4)^{50}\rho/2$ on switched branches). An elementary $2$-dimensional Selberg upper sieve at fixed level $D_s := X^{2 c_s}$ (sifting primes $< z_s := X^{c_s}$, constant sifting ratio $\log D_s / \log z_s = 2$ independent of $X$ and $K$, with two forbidden residue classes modulo every odd prime $\ell \nmid M$ and local factor $\prod_{\ell \mid M}(1 - 1/\ell)^{-1} = O_\rho(1)$) covers \emph{all} rough integers $r$ with $P^-(r) \ge X^c$ (composite as well as prime) and all primes $Mr - 2$, bounding $\#\{r \asymp X/M : P^-(r(Mr - 2)) \ge X^{c_s}\} \ll_{c_s} X/(M L^2)$ \emph{uniformly in $K$} (independent of the Bonferroni parameter $K$). Summing $1/M$ over any $1$-dimensional strip of harmonic width $O(\delta)$ gives total strip cost $O(\delta B(X))$ uniformly in $K$. For switched product strips, dropping a nonnegative strip of the underlying count $\sum_m \beta_m \one_{m-2\text{ prime}}$ before applying $U^{(4)}$ is bounded by the exact same $2$-dimensional Selberg bound, while evaluating the nonnegative majorant $U^{(4)}$ on any $O(\delta)$-wide strip has main term $W_* \cdot O(\delta X/(ML)) = O(\delta B(X))$ directly by Proposition~\ref{prop:p44}, again uniformly in $K$.
  \item \textbf{Good boxes: $N$-independent convolution and placement.} On a good box ($\nu_1 > \cdots > \nu_r$ strictly separated and all support inequalities satisfied throughout the box), let $f_i$ indicate primes in $I_{\nu_i}$ and let $s \in \{U_0, U_0 - L_0\}$ be supported on $Y$-smooth integers $< X^\eta$. The modulus weight is $\lambda = s * f_1 * \cdots * f_r$. Because the intervals $I_{\nu_i}$ are pairwise disjoint above $Y$, \texttt{BoxSeparationDischarge} certifies that every subproduct map and merge with $s$ is injective and hence every factor sequence $\lambda_1^{(N)}, \lambda_2^{(N)}, \lambda_3^{(N)}$ obtained by partitioning $\{1, \dots, r\}$ (with $s$ attached to group~3) is pointwise $1$-bounded with convolution $\lambda_1^{(N)} * \lambda_2^{(N)} * \lambda_3^{(N)} = \lambda$ identically independent of $N$ (the partition itself may depend on $N$). For any nonempty box, let $\ell_i^{\max}$ be the largest prime in $I_{\nu_i}$; the single squarefree integer $\prod \ell_i^{\max}$ passes the support test and supplies the partition into $(d_1, d_2, d_3)$:
  \begin{itemize}[leftmargin=*]
    \item \emph{Ordinary cubic support ($D = X^{3/5 - 50\delta}$):} For $X^{2\varepsilon} \le N \le X^{1/4}$, apply Proposition~\ref{prop:p52} at rescaled $X' = X^{1-10\delta}$ with parameter $\delta' = \varepsilon/(1-10\delta)$; \texttt{PascadiPlacement.ordinary\_short} certifies $(Q_1, Q_2, Q_3)$ satisfy~\eqref{eq:p44} after attaching $s$ ($\eta = \delta/8$). For $X^{1/4} < N \le X^{1/3+\varepsilon}$, \texttt{PascadiPlacement.ordinary\_long} applies Proposition~\ref{prop:p52} directly at scale $X$.
    \item \emph{Selected-group support ($H' = h(x) - 100\delta$, $h(x) := \min((1+x)/2, 1-3x/2)$):} Every selection improving $3/5$ satisfies $1/5 < x < 4/15$, whence $h(x) - 2x \ge 1/15 > 100\delta$ and $2x \le H'$. All prefix-room tests are enforced at the reduced level $H'$. For any $n_0 = \log_X N \in [2\varepsilon, 1/3 + \varepsilon]$ (and up to $0.37$ for switched prime variables, using $0.37 + 5/8 < 1$), \texttt{PascadiAdmissibilityCert.pascadi44\_unified\_placement} and \texttt{PascadiPlacement.selected} (via \texttt{any\_split} + \texttt{append\_room}, transferred from integers to real exponents by rational approximation within margin $\varepsilon$) pack the marks and residual sieve factors into $(Q_1, Q_2, Q_3)$ satisfying~\eqref{eq:p44} with $s$ in group~3.
  \end{itemize}
  \item \textbf{Order of limits.} Take $X \to \infty$ first (so $\Delta = L^{-J} \to 0$ and all discrepancy, diagonal, and mesh-boundary errors vanish at fixed $K, \delta$); next take $K \to \infty$ at fixed $\delta$ (so $\delta^{-1} K h_K e^{h_K} \to 0$ and $W_1^\pm V(Y)/V(Z) \to F, f$ while the level-reduction strip cost stays $O(\delta B(X))$ uniformly in $K$); finally let $\delta \downarrow 0$.
\end{enumerate}

\section{Architecture of the three local estimates $(u, v, w)$}\label{sec:uvw}

Fix $T := 10^{14}$, $\rho := 0.02$, $\xi := 0.04$, $a := 0.16$, $h_* := 0.19$, $s_{\text{cut}} := 0.22$, $b_0 := 0.258$, and $b := 0.259555$. By~\eqref{eq:signed-id} (\texttt{SignedWindowIdentity.extra\_three}) and dyadic summation (\texttt{DyadicWindowing.lean}), Theorem~\ref{thm:main} reduces to three simultaneous asymptotic estimates on $m = p + 2$ ($p \in (X/2, X - 2)$ prime) in units $B(X)$:
\begin{equation}\label{eq:uvw-hyp}
\begin{aligned}
  \sum_p R_a(p+2) &\le (u + o(1)) B(X), \qquad
  \sum_p E(p+2) \le (w + o(1)) B(X), \\
  \sum_p \sum_{\substack{q \mid p+2,\; q\text{ prime} \\ X^a \le q < X^b}} R_a\bigl((p+2)/q\bigr) &\ge (v - o(1)) B(X),
\end{aligned}
\end{equation}
which imply $\limsup \Pi(X)/B(X) \le c := u - v/2 + w$ and the same bound for $\pi_2^*(x)$ and $\pi_2(x)$.

\subsection{Buchstab decomposition, ordinary gains, $U^{(4)}$, and reference price $C_*$}\label{sec:buchstab}

Mark prime divisors of $m = p + 2$ in decreasing exponent order $t_1 > \cdots > t_j$ with partial products $M_j$ and partial exponent sums $w_j$, integrated against harmonic measure $\prod_{i=1}^j dt_i/t_i$. Define two domains:
\begin{itemize}[leftmargin=*]
  \item \emph{Unprimed} (weight $1$, strip~I): $\xi \le t_j < \cdots < t_1 < a$.
  \item \emph{Primed} (weight $1/2$, strips~II and~III): $a \le t_1 < s_{\text{cut}}$ and $\xi \le t_j < \cdots < t_2 < a$ ($j \ge 2$).
\end{itemize}
Set $H_1 := \max(3/5, (1+t_1)/2)$, and for $j = 2, 3, 4$ retain $H_{j-1}$ and maximize over $h(x)$ for groups of sum $x$ containing $t_j$ and at least one earlier mark whose unused exponents $v_1 \ge \cdots \ge v_l$ pass the prefix-room test $x + \sum_{i < r} v_i + 2v_r < h(x)$ for every $1 \le r \le l$. Put $d_j := H_j - w_j$ and $\cD := \{d_3 > 2t_3\}$. Let $E_j := \one_{M_j \mid m} R_\xi(m/M_j)$ and $T_j := \one_{M_j \mid m} R_{t_j}(m/M_j)$.

On the unprimed domain, $R_a(m) = R_\xi(m) - \sum_{\xi \le t_1 < a} T_1$. On the primed domain, the first quotient starts at cutoff $a$ (not $t_1$), so extracting its least prime divisor in $[\xi, a)$ gives the exact identity
\begin{equation}\label{eq:primed-start}
  \one_{q_1 \mid m} R_a(m/q_1) = E_1 - \sum_{\xi \le t_2 < a} T_2.
\end{equation}
Iterating Buchstab's identity $T_j = E_j - \sum_{\xi \le t_{j+1} < t_j} T_{j+1}$ ($j \ge 1$ unprimed, $j \ge 2$ primed) and dropping $-T_3 \le 0$ on $\cD^c$ yields on each domain the exact pointwise majorant
\begin{equation}\label{eq:buchstab-4}
  -\sum_1 E_1 + \sum_2 E_2 - \sum_{3, \cD} E_3 + \sum_{4, \cD} T_4,
\end{equation}
plus $R_\xi(m)$ once on the unprimed domain; on the \emph{outer strip} $s_{\text{cut}} \le t_1 < b$, we retain $-\frac{1}{2} R_a(m/q)$ directly. Applying upper bounds to positive terms and lower bounds to negative terms via Lemma~\ref{lem:prime-red} and Section~\ref{sec:box}, the delay equations $(sF(s))' = f(s-1)$ ($s > 3$) and $(sf(s))' = F(s-1)$ ($s > 2$) collapse the fourth and third terms at level $H_3$ (leaving the fourth-mark gain $G_4$ or $G'_4$), then collapse to $H_2$ (leaving $G_3$ or $G'_3$), then to $H_1$ (leaving $G_2$ or $G'_2$), and finally produce the ordinary baseline
\[
  U - P/2 - D_P - (G + G'/2),
\]
where $U = \cU(3/5, a) = \frac{10}{3}(1 + \int_1^{7/4} \frac{\log v}{1+v}\,dv)$, $P = \int_a^{b_0} \cV(d(t), a)\,dt/t$, and the \emph{extended tail} $D_P = \frac{1}{2}\int_{b_0}^b \cV(d(t), a)\,dt/t$ with $d(t) = \max(3/5 - t, h(t) - t)$, while $G = G_2 + G_3 + G_4$ and $G' = G'_2 + G'_3 + G'_4$ integrate the nonnegative level-change differences $\cU(H_1 - w_2, t_2) - \cU(d_2, t_2)$, $\cV(d_3, t_3) - \cV(H_2 - w_3, t_3)$, and $\one_{\cD}(\cU(H_3 - w_4, t_4) - \cU(d_4, t_4))$ on the unprimed and primed domains (raw before the factor $1/2$).

\paragraph{Nonnegative majorant $U^{(4)}$, switched product distribution, and reference price $C_*$.}
To bound shifted counts $\sum_m \alpha_m \one_{m - 2\text{ prime}}$ for products $m = p m'$ carrying a marked prime factor $p \in [X^\xi, X^{0.37}]$ (weighted by the indicator $\one_I(p)$ of its dyadic/geometric box $I$, hence $1$-bounded and satisfying~\eqref{eq:sw} by Siegel--Walfisz) and a \emph{nonnegative} complementary coefficient $\beta_{m'} \ge 0$ bounded by a fixed divisor function $\tau_j(m')$ and supported on $P^-(m') \ge X^c$ (for a fixed $c > 0$ depending only on the fixed mesh and finite recursion depth, not on $X$: $c = a$ in $E(m)$, $c \ge \rho/2$ in direct applications, and $c \ge (1/4)^{50}\rho/2$ inside the $50$-iteration recursion), we construct a purely nonnegative upper sieve $U^{(4)}(n) = \sum_{q \mid n} \lambda_U(q) \ge \one_{n\text{ prime}}$ on $n = m - 2$ at base level $3/5$, root cutoff $1/5$ ($\cU(3/5, 1/5) = 10/3$), and marks in $[\xi, 1/5)$ up to depth $4$, plus a fifth-mark level change on $t_1 \in [0.14, 0.20)$, $t_5 \in [\rho, t_4)$. Specifically, for $K_5$ (\texttt{verify\_k5\_routed\_j3.rs}, $n = 1600$), on the positive fourth term in $\cD$ we expand to a fifth mark $t_5$ and set $(U, V, C, S) = n(t_1, t_5, t_4, t_2 + t_3)$ with integer cell corners $(u, v, c, s)$, $w := u + v + c + s$, and $Y = 2n(t_2 - t_3)$. The inherited level $H_4$ is bounded above by $p = \max(6n/5, 2n - 3(u+c), \min(2n-4u, \max(n+s+1, \min(n+s+c+2, 2n-3(s+c)))))$ (covering base $3/5$, $(t_1, t_4)$, $(t_2, t_3)$, and $(t_2, t_3, t_4)$), and we set $b := \max(p, 2(w+2v+6))$. Selecting the new pair $(t_1, t_5)$ yields level $q = \min(n+u+v, 2n-3(u+v+2))$, and the code retains only cells passing the explicit filter $q > b$, together with $s \le \texttt{last} := \min(\lfloor(q-2u-2v-4c-10)/2\rfloor, \lfloor(q-2u-6v-2c-12)/2\rfloor)$ (enforcing prefix room $U+V+S+2C \le q/2$ for $t_4$ and $q - 2(U+V+C+S) \ge 4V$ across the entire cell) and the prefix-room bounds on $Y \in (l, r)$ ($l = \max(0, 2u+2+4(s+1)-6n/5, 4(u+v+2)+6(s+1)-2q)$, $r = \min(4u-2(s+1), 2s-4(c+1), q-2(u+v+s+3))$). At any interior point with actual mark sum $W_{\mathrm{act}} = (U+V+C+S)/n \ge w/n$ (excess $\varepsilon_w := W_{\mathrm{act}} - w/n \in [0, 4/n]$), we have $H_{\mathrm{new}} \ge q/(2n)$ and $H_{\mathrm{old}} \le b/(2n)$ with $b/(2n) - W_{\mathrm{act}} \ge 2(v+1)/n \ge 2V/n$; because $D \mapsto \cV(D, z)$ is concave on $D \ge 2z$ (since $s f'(s) = F(s-1) - f(s) \ge 0$ is nonincreasing on $s \ge 2$), shifting both arguments rightward by the common offset $\varepsilon_w \ge 0$ decreases the difference:
\[
  \cV(H_{\mathrm{new}} - W_{\mathrm{act}}, V/n) - \cV(H_{\mathrm{old}} - W_{\mathrm{act}}, V/n)
  \ge \cV\bigl((q - 2w)/(2n), V/n\bigr) - \cV\bigl((b - 2w)/(2n), V/n\bigr).
\]
Moreover, $\partial_z(\cV(D_1, z) - \cV(D_2, z)) = e^{-\gamma}(F(D_2/z - 1) - F(D_1/z - 1))/z^2 \ge 0$ for $D_1 \ge D_2 \ge 2z$ (since $F$ is nonincreasing), so replacing $V/n$ by its lower corner $v/n$ bounds the difference from below. Since $t_2 = (2S + Y)/(4n)$ and $t_3 = (2S - Y)/(4n)$, the Jacobian determinant is $|\partial(t_2, t_3)/\partial(S, Y)| = 1/(4n^2)$ and $t_2 t_3 = (S^2 - Y^2/4)/(4n^2)$; the factors $4n^2$ cancel identically, giving the exact harmonic measure
\[
  \frac{dt_2\,dt_3}{t_2 t_3} = \frac{dS\,dY}{S^2 - Y^2/4} \ge \frac{dS\,dY}{S^2}
  \qquad (Y > 0),
\]
with no factor of $1/2$. Each cell therefore contributes at least $(\cV((q-2w)/(2n), v/n) - \cV((b-2w)/(2n), v/n))(r - l)/((u+1)(v+1)(c+1)(s+1)^2)$, certifying the integer receipt $\widehat{K}_5 := 270657299391 \le T K_5$.

Write $W_U(m) := \sum_q \lambda_U(q)\one_{(q, m) = 1}/\varphi(q)$ and $W_* := \sum_q \lambda_U(q)/\varphi(q) \le (C_* + o(1))\frakS/L$ (note that while $\lambda_U$ is signed inside the dispersion sum, $U^{(4)}(n) \ge 0$ pointwise). Because the dispersion prime $p \in [X^\xi, X^{0.37}]$ carries its box indicator $\one_I(p)$ (satisfying~\eqref{eq:sw}) and $0.37 + 5/8 < 1$, Proposition~\ref{prop:p44} and \texttt{PascadiPlacement.selected} (together with \texttt{ordinary\_short}/\texttt{ordinary\_long} and the two-capacity split $(t-\delta, \lambda-t+\delta)$ on $1/3 < t \le 0.37$) imply $\sum \one_I(p) \beta_{m'} (U^{(4)}(pm' - 2) - W_U(pm')) \ll_A X L^{-A}$ after truncating $\beta_{m'}$ at $L^H$ and separating outer exponent boxes of ratio $1 + L^{-J}$ (on each fixed box, any moving cutoff such as $P^-(m') \ge p$ or $x_2 d$ is replaced by the fixed box endpoint, with ambiguous pairs costing $O_c(X(\Delta + X^{-c}))$ and absorbed by Cauchy--Schwarz against the unsigned divisor envelope $W_{\mathrm{abs}}(t) := \sum_q |\lambda_U(q) K_q(t; 2)|$). For any modulus $q \le X$ appearing in $\lambda_U(q)$, every marked prime factor of $q$ exceeds $X^\rho$, so $q$ has at most $\lfloor 1/\rho \rfloor = 50$ prime factors $\ge X^\rho$ and hence at most $O_\rho(1)$ ordered decompositions into $\le 5$ marks plus a residual linear-sieve divisor; thus $|\lambda_U(q)| = O_\rho(1)$ uniformly. Setting $c_0 := \min(c, \xi)$, every prime factor of $m = p m'$ exceeds $X^{c_0}$ (so at most $\lfloor 1/c_0 \rfloor$ prime factors divide $m$), whence replacing $W_U(m)$ by $W_*$ costs $O_{c_0,\rho}(\sum_{\ell \mid m} L^2/(\ell-1)) = O_{c_0,\rho}(X^{-c_0} L^2)$ per product. Using the certified integer receipts $(\widehat{K}_2, \widehat{K}_3, \widehat{K}_4, \widehat{K}_5) := (1504128661335,\; 5350955275779,\; 1810999301760,\; 270657299391)$ (\texttt{verify\_kernel\_j5.rs}, \texttt{verify\_k5\_routed\_j3.rs}), the resulting uniform upper coefficient is
\begin{equation}\label{eq:cstar}
  C_* := \frac{10}{3} - \frac{\widehat{K}_2 + \widehat{K}_3 + \widehat{K}_4 + \widehat{K}_5}{T}
  = \frac{973189778385205}{3 \cdot 10^{14}} \approx 3.243965928.
\end{equation}

\subsection{Unified $50$-iteration recursive gain tables $(G_{\mathrm{rec}}, U_{\mathrm{rec}}, H_{\mathrm{rec}})$}\label{sec:rec}

On any selected-group branch with level $H = h(x) > 3/5$, total mark sum $w_{\mathrm{m}}$, and residual allowance $0 < d \le H - w_{\mathrm{m}}$, define the ratio $R_{\mathrm{rat}} := (1 - w_{\mathrm{m}})/d$ (always keeping the original first mark $\in [\xi, b) \subset [\xi, 0.37]$ as the dispersion prime variable in switched product estimates). Because $2H \le 1 + x \le 1 + w_{\mathrm{m}}$, we have $2d \le 1 - w_{\mathrm{m}}$, i.e., $R_{\mathrm{rat}} \ge 2$. Moreover, inserting a new smallest mark $r < d/2$ leaves allowance $d - r$ and ratio $(1 - w_{\mathrm{m}} - r)/(d - r) = R_{\mathrm{rat}} + (R_{\mathrm{rat}} - 1)v \ge 2 + v$ where $v = r/(d - r)$.

\begin{lemma}[Unified recursive table at $C_*$]\label{lem:rec}
Let $N := 60{,}000$, and construct nondecreasing integer arrays $\widehat{G}^{(k)}[i]$ ($0 \le i \le N$), $\widehat{H}^{(k)}[i]$ ($0 \le i \le N/2$), and $\widehat{U}^{(k)}[i]$ ($0 \le i \le N/3$) at scale $T$ by $50$ iterations from $\widehat{G}^{(0)} \equiv 0$, with associated normalized left step functions $G^{(k)}(v) := \widehat{G}^{(k)}[\lfloor Nv\rfloor]/T$, $H^{(k)}(s) := \widehat{H}^{(k)}[\lfloor Ns\rfloor]/T$, and $U^{(k)}(s) := \widehat{U}^{(k)}[\lfloor Ns\rfloor]/T$ satisfying at every step (with every entry rounded \emph{down} to integer units $1/T$):
\begin{align}
  H^{(k)}(s) &\le \int_0^{s/(1-s)} G^{(k-1)}(v)\,\frac{dv}{v}, \qquad
  U^{(k)}(s) \le \int_0^{s/(1-s)} H^{(k)}(v)\,\frac{dv}{v}, \label{eq:delay-rec} \\
  G^{(k)}(V) &\le \max_{u \le V} \max\Bigl\{ U^{(k)}\bigl(\min(u, 1/3)\bigr),\; \mathrm{cap}(u),\; \max_{(A,B)} \bigl(U^{(k)}(A) + W_{\mathrm{row}}^{(k)}(A, B, u)\bigr) \Bigr\}, \label{eq:g-rec}
\end{align}
where $\mathrm{cap}(u) := \one_{u \ge 0.94}(2 - C_* p_\omega(3)/u)_+$ ($p_\omega(t) := \sup_{y \ge t} \omega(y)$), and for each admissible pair $1/4 \le A < 1/3 < B < 1/2$ with $2A + B < 1$ and $u \ge B$,
\begin{align*}
  W_{\mathrm{row}}^{(k)}(A, B, u)
  &:= \int_A^B \frac{\log\frac{1-A-x}{A}}{x(1-x)}\,dx
  - 2\int_A^{1-2A} \frac{\log(x/A)}{x+A}\,dx \\
  &\quad + \int_A^B \frac{H^{(k)}\bigl(\frac{A}{1-x}\bigr)}{2x(1-x)}\,dx
  - \frac{C_*}{2}\int_A^B p_\omega\!\left(\frac{2+u-B}{x} - 2\right)\frac{\log(x/A)\log(B/x)}{x^2}\,dx.
\end{align*}
Then at every step $k \ge 1$: (i) $G^{(k)}(v)/d$ is a valid upper-density saving (below $\cU(d, vd)$) whenever $R_{\mathrm{rat}} \ge 2 + v$; (ii) $H^{(k)}(s)/d$ and its continuous integral $A_c^{(k)}(s) := \int_0^{s/(1-s)} G^{(k-1)}(v)\,dv/v$ are valid lower-density gains (above $\cV(d, sd)$) whenever $R_{\mathrm{rat}} \ge 2$.
\end{lemma}

\begin{proof}
By induction on $k$ (base $\widehat{G}^{(0)} \equiv 0$ trivial). Given $G^{(k-1)}$ on $R_{\mathrm{rat}} \ge 2 + v$, expanding a lower sieve at cutoff $sd$ down to $0$ (each table vanishes below $1/N$, so cutoffs stay bounded away from $0$ at fixed depth) and inserting $r = vd/(1+v) < d/2$ produces $R_{\mathrm{rat}}' \ge 2 + v$, proving (ii) for $A_c^{(k)}$ and its integer lower Riemann step sum $\widehat{H}^{(k)}[i] = \sum_{j=1}^{\lfloor Ni/(N-i)\rfloor} \lfloor \widehat{G}^{(k-1)}[j-1]/j \rfloor \le T A_c^{(k)}(i/N)$ (the $j = 1$ summand vanishes since $\widehat{G}^{(k-1)}[0] = 0$, and for $j \ge 2$ we have $\log(j/(j-1)) \ge 1/j$ alongside monotonicity of $\widehat{G}^{(k-1)}$). Repeating the delay step gives $\widehat{U}^{(k)}[i] \le T \int_0^{(i/N)/(1-i/N)} H^{(k)}(v)\,dv/v$ on $i \le N/3$, which is nondecreasing and valid on $R_{\mathrm{rat}} \ge 2$.

For the weighted row $W_{\mathrm{row}}^{(k)}(A, B, u)$ at $v \ge u \ge B$ with $R_{\mathrm{rat}} \ge 2 + u$, impose cutoff $Ad$ on the residual quotient $m'$ and count its distinct prime factors in $[X^{Ad}, X^{Bd})$ by $k'$. Applying the pointwise upper identity $R_{Bd}(m') \le R_{Ad}(m')(1 - k'/2 + (k'-2)_+/2)$:
\begin{itemize}[leftmargin=*]
  \item The constant term $R_{Ad}(m')$ gives upper density $\cU(d, Ad) - U^{(k)}(A)/d$. Since $2A + B < 1$, we have $\cU(d, ud) - \cU(d, Ad) = -2\int_A^{1-2A} \frac{\log(x/A)}{x+A}\frac{dx}{d}$ by the linear-sieve delay equation on $[3, 1/A]$.
  \item Each marked factor $p_1 = X^{xd}$ ($x \in [A, B)$) in $-k'/2$ leaves allowance $(1-x)d > 2Ad$ and ratio $(1 - w_{\mathrm{m}} - xd)/((1-x)d) \ge 2$, so by the inductive hypothesis its lower density is at least $\cV((1-x)d, Ad) + H^{(k)}(A/(1-x))/((1-x)d)$. Using $\cV((1-x)d, Ad) = \frac{2}{d(1-x)}\log\frac{1-A-x}{A}$ and weighting by $1/2$ gives the first and third integrals of $W_{\mathrm{row}}^{(k)}$; at scale $T$, the integer step sum $\texttt{sum\_corr} := \sum_{j=a+1}^b \lfloor N \widehat{H}^{(k)}[\lfloor Na/(N-j+1)\rfloor]/(2j(N-j+1))\rfloor$ bounds $T \int_A^B \frac{H^{(k)}(A/(1-x))}{2x(1-x)}\,dx$ from below and adds directly to $\widehat{U}^{(k)}[a]$.
  \item The positive excess $(k'-2)_+/2$ counts (after discarding repeated prime factors $\ge X^{Ad}$ at negligible cost $O(X^{1 - Ad + o(1)})$), with weight $1/2$, every triple $x_1 < x_2 < x_3$ in $[A, B)$ where $x_1, x_2$ are the two smallest factors in $[Ad, Bd)$ and $x_3$ is any later factor in $(x_2, B)$. The remaining cofactor has all prime factors $\ge X^{x_2 d}$ and Buchstab argument $y = (R_{\mathrm{rat}} - x_1 - x_2 - x_3)/x_2 \ge (2 + u - B)/x_2 - 2 > 2$. Integrating $dx_1/x_1$ over $[A, x_2]$ and $dx_3/x_3$ over $[x_2, B]$ at fixed $x = x_2$ gives density $\le \frac{1}{2d} p_\omega((2+u-B)/x - 2) \log(x/A)\log(B/x)\,dx/x^2$. Applying the switched majorant $U^{(4)}$ (coefficient $C_*$) with the retained original first mark as prime variable gives the fourth integral.
\end{itemize}
Finally, for $\mathrm{cap}(u)$ ($u \ge 0.94$), relaxing the cutoff to $ud$ and applying $U^{(4)}$ directly to the unmarked residual cofactor (argument $R_{\mathrm{rat}}/u \ge (2+u)/u \ge 3$) yields upper density $\le C_* p_\omega(3)/(ud)$, saving $(2 - C_* p_\omega(3)/u)_+/d$ below $\cU(d, ud) = 2/d$. Because $2/d$ is constant on $[1/3, 1]$ and $U^{(k)}$ is nondecreasing on $[0, 1/3]$ (with $\widehat{G}^{(k)}[0] = 0$), taking the running maximum over $u \le V$ preserves validity at every $V \in [0, 1]$. For the finite $50$-iteration depth at mesh $1/N$, every switched application uses a strictly positive cutoff $\ge (1/4)^{50} d$ (bounded below by a fixed positive constant depending only on $N$ and $50$, not $X$).
\end{proof}

Evaluating Lemma~\ref{lem:rec} at $C_* = 973189778385205 / (3 \cdot 10^{14})$ with $8$ row offsets per $B \in [0.335, 0.455]$ ($\Delta B = 0.0005$) for $50$ iterations (\texttt{verify\_all.rs}, \texttt{verify\_kernel\_j5.rs}, \texttt{verify\_k5\_routed\_j3.rs}) certifies the single unified integer table $(\widehat{G}_{\mathrm{rec}}, \widehat{H}_{\mathrm{rec}})$ with entries $\widehat{H}_{\mathrm{rec}}[30000] = 6197826231183 \le T H_{\mathrm{rec}}(1/2)$ and $\widehat{H}_{\mathrm{rec}}[29999] = 6196699014038 \le T H_{\mathrm{rec}}(29999/60000)$ (and $J_1$ below uses the $49$-th iterate $G^{(49)}$ inside $A_c^{(50)}$).

\paragraph{Weak-$R_{\mathrm{rat}} \ge 2$ conservative table $g_9$.}
On branches where only $R_{\mathrm{rat}} \ge 2$ is guaranteed (needed in $J_3$ for the $9$-iteration table $\widehat{g}_9$ at mesh $N = 12{,}000$, \texttt{verify\_k5\_routed\_j3.rs}), each row $(A, B)$ is still deposited at index $B$ (so $V \ge B$ remains enforced by the running maximum), but the extra $+u$ in $R_{\mathrm{rat}} \ge 2 + u$ is omitted, leaving Buchstab argument $y = (2 - x_1 - x_2 - x_3)/x_2$. Using the conservative switched price $C_{\mathrm{old}} := 488182717267757/(1.5\cdot 10^{14}) > C_*$ and $p := 71/125 = 0.568 > p_\omega(2)$, the baseline triple term pays $p/x_2$ on the cofactor. Whenever $B > 2p/(1+3p) = 71/169 \approx 0.42012$ (i.e., $B > 0.420$), $y$ can enter $(1, 2)$ where the cofactor is a single prime of exponent $x_4 := 2 - x_1 - x_2 - x_3 \ge 2 - 3B > 0$ and density $1/x_4$ exceeds $p/x_2$ by $((1+p)x_2 + p(x_1+x_3) - 2p)/(x_2 x_4)$. Setting $u_i := B - x_i \ge 0$ and $\Delta := (1+3p)B - 2p > 0$, positivity holds on the simplex $\{p u_1 + (1+p) u_2 + p u_3 \le \Delta\}$, where each $x_i \ge B - \Delta/p =: x_{\min} > A$. Bounding $x_1 x_2^2 x_3 \ge x_{\min}^4$ and $x_4 \ge 2 - 3B$ and integrating $(\Delta - p u_1 - (1+p)u_2 - p u_3)$ over that simplex (volume $\Delta^4/(24 p^2(1+p))$) adds the explicit upper bound
\[
  \frac{C_{\mathrm{old}}\,\Delta^4}{48\,p^2(1+p)(2-3B)\,x_{\min}^4}
\]
to the triple excess before flooring the row gain, matching \texttt{compact\_w} in \texttt{verify\_k5\_routed\_j3.rs} verbatim.

\subsection{Disjoint and incremental savings: complete accounting ledger}\label{sec:ledger}

The four extra saving families below act either on strictly disjoint summands of~\eqref{eq:buchstab-4} or as certified incremental refinements subtracting the exact prior credit on the same summand (all upgraded components use $(G_{\mathrm{rec}}, H_{\mathrm{rec}})$, while $J_3$ uses $g_9$):
\begin{enumerate}[leftmargin=*]
  \item \textbf{Outer strip $t_1 \in [0.22, b)$ ($J_1$, crosses $b_0 = 0.258$).} Here $d(t_1) = \min((1-t_1)/2, 1-5t_1/2) \ge 0.3511125 > 2a$ (\texttt{enlarged\_single\_mark\_bounds}) and $R_{\mathrm{rat}} = (1-t_1)/d(t_1) \ge 2$. Integrating $J_1 = \int_{0.22}^b A_c^{(50)}(a/d(t))/(2t d(t))\,dt$ in \texttt{verify\_all.rs} certifies $\widehat{J}_1 := 910030220801 \le T J_1$ (replacing the older $901459832304$ in \texttt{FixedCutoffBridge.lean}, a net gain of $+8570388497/T$).
  \item \textbf{Middle strip $t_1 \in [0.19, 0.22)$ ($J_5$ and terminal terms).} On $\cD$, expanding $+T_4 = E_4(\rho) - \sum_{\rho \le t_5 < t_4} T_5(t_5)$ on $t_4 \ge \xi$ yields two disjoint pieces: (a) the negative fifth-mark sum on $t_5 \in [\rho, t_4)$ (\texttt{extend5(3200)} with $H_{\mathrm{rec}}$, \texttt{verify\_kernel\_j5.rs}), where the factor $2$ in the denominator $2(u+1)(c+1)(s+1)^2$ incorporates the primed weight $1/2$ of strip~III (since $dt_2\,dt_3/(t_2 t_3) = dS\,dY/(S^2 - Y^2/4)$ has unit coefficient), certifying $\widehat{J}_5 := 888572646261 \le T J_5$ (weighted, hence doubled in $v$ before multiplying $v$ by $1/2$); and (b) the positive count $+E_4(\rho)$ (quotient avoiding primes $< X^\rho$), where single-group level increases over $H_4$ (\texttt{verify\_edges\_cells.rs}, $n = 1000$, justified by Lemma~\ref{lem:e4-place} below) certify $2436871632/T$ (raw before $1/2$). On the strictly separate summand $-E_3(\xi)$ on $\cD$ (expanding to short fourth marks $t_4 \in [\rho, \xi)$, \texttt{verify\_edges\_cells.rs}, $n = 2800$, where again the factor $2$ in $2(i+1)(c+1)(s+1)^2$ is the primed weight $1/2$, so $38662473920/T$ is already weighted and appears as $2\cdot 38662473920/T$ in $v$), we certify $2\cdot 38662473920/T$ (raw in $v$).
  \item \textbf{Lower strips $t_1 \in [0.04, 0.19)$ on $\cD$ ($J_3$ + \texttt{routed}).} On $H_3 > 3/5$, put $B_j := 5/8 - w_j \ge H_j - w_j = d_j$ and reserve $r_3 := B_3^{-1}\int_0^{\xi/(B_3-\xi)} g_9(v)\,dv/v$ from $-E_3(\xi)$ and $r_4(y) := g_9(y/B_4)/B_4$ ($y = t_4 \ge \xi$) from $+T_4$, where $g_9 = \widehat{g}_9/T$ is the conservative weak-$R_{\mathrm{rat}}\ge 2$ $9$-iteration table of \texttt{verify\_k5\_routed\_j3.rs} ($N = 12{,}000$, valid regardless of whether $2H_4 \le 1 + w_3$ holds). Since $B_4 \ge d_4$ and $g_9$ is nondecreasing, $r_4(y) \le g_9(y/d_4)/d_4$. Substituting $v = y/(B_3 - y)$ yields the exact reservation identity
  \[
    r_3 + \int_\xi^{t_3} r_4(y)\,\frac{dy}{y} = \frac{1}{B_3} \int_0^{t_3/(B_3 - t_3)} g_9(v)\,\frac{dv}{v}.
  \]
  On each distinct-index cell $(i, j, k)/n$ ($t_1 = (i+x)/n$, etc., $B = 5n/8 - i - j - k$, $z = B - k$, $h = \lfloor N k/z \rfloor$), the integral up to $k/z$ is bounded below by $P$ (using $\log((r+1)/r) \ge 2/(2r+1)$) and the remaining tail from $k/z$ to $(k+s)/(z - x - y - 2s)$ is bounded below by $g_9[h](\frac{s}{k+1} + \frac{x+y+2s}{z})$, whose cell average against $D_0 = n/(B(i+1)(j+1)(k+1))$ yields the positive $g_9[h](\frac{1}{2(k+1)} + \frac{2}{z})$ term in \texttt{verify\_k5\_routed\_j3.rs} (while log-convexity of $D$ averages $P$ at the midpoint). Adaptive mesh $n = 8000$ ($6^3$ child refinement) certifies $100T J_{3,A} \ge 38181305476382$ (strip~I) and $100T J_{3,B} \ge 38815651736160$ (strip~II, raw). On $+T_4$, \texttt{routed(2800)} (using $G_{\mathrm{rec}}$ where $2H_4 \le 1 + w_3$ via \texttt{ThirdMarkRecovery.admissible\_strong} and $H_{\mathrm{rec}}$ on fifth marks) explicitly subtracts the upper cell bound $\lceil 2n \widehat{g}_9[\lceil 2N(c+k)/b\rceil]/b\rceil$ on $T r_4$ \emph{before} taking $(\cdot)_+$, certifying $\widehat{\texttt{fourthA}} := 205304596934$ and $\widehat{\texttt{fourthB}} := 187184824506$ (\texttt{verify\_k5\_routed\_j3.rs}).
  \item \textbf{Discarded triples $t_1 \in [0.04, 0.22)$ on $\cD^c \cap \{H_3 > 3/5\}$ (\texttt{dense}).} On $\cD^c = \{H_3 \le w_3 + 2t_3\}$, the term $-T_3 \le 0$ was dropped in~\eqref{eq:buchstab-4}, so neither $J_3$, \texttt{routed}, nor $J_5$ touches $\cD^c$. On mesh $n = 20{,}000$, set $k := \lfloor n t_3 \rfloor$, $z_{\max} := (k+1)/n$, and let $d := D/(2n) \le d_3$ be the certified cell lower bound on $d_3 = H_3 - w_3$ ($d \le 2t_3$). Dropping the cutoff of $-T_3$ from $z_{\max}$ to $d/2$ (enforcing $w_3 + 3z_{\max} \le 1$ so the Buchstab argument stays $\ge 2$) pays switched tail price $\le C_* p_\omega(2)(2/d - 1/z_{\max})$ against the lower density at $d/2$ (bounded below by $\widehat{H}_{\mathrm{rec}}[29999]/(Td)$, or improved by expanding $T_3$ to $d/4$). In the $d/4$ option, $\cV(d, d/4) = \int_{d/4}^{d/2} \frac{2}{d-y}\frac{dy}{y}$; for each subinterval $\alpha = y/d \in [1/4, 1/2)$, either keep residual allowance $e = d$ ($\Delta = 0$) or select a new group containing $y$ with level $H' > 3/5$ and allowance $e = d + \Delta \le \min(H' - w_3, 4y)$. Since $w_3 + 2t_3 \ge 3/5$ and $w_3 \ge 3t_3$ give $w_3 \ge 9/25$ and $w_3 + e \le 5/8$ gives $2e \le 1 - w_3$, \texttt{TwinUpper316.strong\_fourth} certifies $(1 - w_3 - y)/(e - y) \ge 2 + y/(e - y)$. Writing $\gamma = \Delta/d$, subtracting the improved upper bound $\frac{2}{e-y} - \frac{G_{\mathrm{rec}}(y/(e-y))}{e-y}$ from $\frac{2}{d-y}$ leaves, in units $1/d$, at least
  \[
    \frac{2\gamma}{(1-\alpha)(1-\alpha+\gamma)} + \frac{G_{\mathrm{rec}}\bigl(\alpha/(1-\alpha+\gamma)\bigr)}{1-\alpha+\gamma}
  \]
  (monotone in $\alpha$ by \texttt{TwinUpper316.gain\_formula} and \texttt{slice\_gain\_mono}), whose integer sum (at scale $T$) over $[1/4, 1/2)$ is then compared via $\max(\cdot, \widehat{H}_{\mathrm{rec}}[29999])$ before subtracting the switched tail. Since $p_\omega(2) \le 56714612627855/T < 56714613/10^8$, exact cross-multiplication verifies $C_* p_\omega(2) < 55194081656672666500665/(3\cdot 10^{22}) < 1.839803 < 1.84$ and $\widehat{H}_{\mathrm{rec}}[29999] = 6196699014038$. At $n = 20{,}000$, $R = 96$, \texttt{verify\_all.rs} certifies $(I, II, III) = (589392751500,\; 1892626613652,\; 1831627329513)$ (scale $100T$, weighted total $2I + II + III = 4903039446165$).
\end{enumerate}

\begin{lemma}[Terminal insertion placement on $+E_4(\rho)$]\label{lem:e4-place}
On every winning cell $(v_1, v_2, v_3, v_4)$ (cell lower sum $w_0 = \sum v_i/n$, actual sum $W$, selected subset sum $x \in [X, U]$) and mask of \texttt{verify\_edges\_cells.rs} ($n = 1000$, residual upper linear sieve on $[Y, X^z)$ at $z = \rho$, winning nominal level $Q \in ((1+U)/2, 5/8]$), every accepted modulus divisor on the box satisfies Proposition~\ref{prop:p44} at reduced level $H := Q - 100\delta$ for all $n_0 = \log_X N \in [2\varepsilon, 1/3 + \varepsilon]$ and $0 < 100\delta < 2/(504n)$.
\end{lemma}

\begin{proof}
Set the asymmetric cut bounds $B := 2Q - 1 - 100\delta$ and $U_2 := (2 - 2Q)/3$, with $v := n_0 - \varepsilon \le 1/3$.
\begin{enumerate}[leftmargin=*]
  \item \emph{Outside marks (\texttt{GreedyChainCut.greedy}).} Every winning mask satisfies $Q > h_0/(2n) \ge (1+U)/2$ on the $504n$-grid (directly for a singleton; for a multi-mark subset, $U \le 2Q - 1 \le 1/4$ gives $2 - 3X \ge 1 + U$ and $5/4 \ge 1 + U$, while \texttt{cap} keeps each prior outside-mark prefix plus $X$ at most $(1+U)/2$, so $h_0/(2n) \ge (1+U)/2$). Thus $2Q - 1 - U \ge 2/(504n) > 100\delta$, giving $x \le U \le B < U_2$ and $H - B = 1 - Q \ge 3/8 > 1/3 \ge v$. Because \texttt{cap} enforces $Q \le 5/8$ and \texttt{Support} $(H - B)$ on the outside marks \texttt{comp} ($\mathrm{prefix} + 2v_i \le 1 - Q$), \texttt{greedy} splits \texttt{comp} into $f$ (group~1, $\mathrm{mass}\,f \le v$) and $g$ (group~3, $\mathrm{mass}\,g \le H - B - v = 1 - Q - v$).
  \item \emph{Residual cut (\texttt{GreedyChainCut.single}).} Every accepted residual prime list \texttt{xs} at reduced residual level $H - W$ obeys \texttt{Support} $(H - W)$ \texttt{xs} (via \texttt{odd\_room}) with largest prime $\ell_1$ satisfying $3\log_X \ell_1 \le \min(3z, H - W) \le \min(3z', Q - w_0) =: m$ ($z' = z + 1/n$). The bound \texttt{end} ($2Q + 3U + m \le 2$) gives $x + m/3 \le U_2$, while \emph{either} \texttt{short} ($8Q + m \le 5$) gives $m/3 \le U_2 - (2Q - 1) < U_2 - B$ \emph{or} \texttt{cover} ($14Q \le 8 + 3X$) gives $B - x < (2Q - 1) - x \le U_2 - (2Q - 1) < U_2 - B$. Since \texttt{single} requires only this disjunction, it produces a greedy prefix cut \texttt{Cut} $B\;U_2\;x\;\texttt{xs}\;p\;q$.
  \item \emph{Final packing and strict margins (\texttt{GreedyChainCut.finish}).} Formally verified in Lean~4 (\texttt{0 sorry}), \texttt{finish} yields $Y \in [B, U_2]$ and a packing of \texttt{xs} into $(Q_1, Q_2, Q_3) \le (v, Y, H - v - Y)$: if $\mathrm{mass}\,g \ge H - U_2 - v$, group~3 is frozen at $Y := H - v - \mathrm{mass}\,g \in [B, U_2]$ and \texttt{greedy} packs \texttt{xs} into groups~1 and~2 (room $H - W$); otherwise $p$ goes to group~2 ($Y := x + \mathrm{mass}\,p \in [B, U_2]$, or $Y := B$ if \texttt{xs} is exhausted) and \texttt{greedy} packs the tail $q$ into groups~1 and~3 ($\mathrm{mass}\,g < H - U_2 - v \le H - Y - v$). Attaching $s < X^\eta$ to group~3, $Y \in [2Q - 1 - 100\delta, (2-2Q)/3]$ gives
  \[
    2n_0 + Y + 2(H - v - Y + \eta) \le 1 - 100\delta + 2\varepsilon + 2\eta \le 1 - 15\varepsilon,
  \]
  \[
    2n_0 + 5Y + 2(H - v - Y + \eta) \le 2 - 200\delta + 2\varepsilon + 2\eta \le 2 - 40\varepsilon,
  \]
  discharging Proposition~\ref{prop:p44} on the whole box. \qedhere
\end{enumerate}
\end{proof}

\begin{lemma}[Ordinary cell volume, harmonic bonus, and tilted chord mean in \texttt{verify\_kernel\_j5.rs}]\label{lem:kernel-j5}
In \texttt{verify\_kernel\_j5.rs} (for $k \in \{2, 3, 4\}$ with cell coordinates $m + u_m$, $u_m \in [0, 1]$, smallest mark $z + \zeta$, and $w = z + \sum_{m \in M} m$):
\begin{enumerate}[leftmargin=*]
  \item \emph{Partial-cell volume and tie weights:} \texttt{fraction(h)/144} equals the exact volume of $\{(\upsilon_1, \upsilon_2, \upsilon_3) \in [0, 1]^3 : 2\upsilon_1 + 2\upsilon_2 + 6\upsilon_3 < h\}$ (\texttt{KernelVolume.cube} in \texttt{Volume.lean}, \texttt{0 sorry}), on which $d_3 > 2t_3$ holds strictly (for $k = 4$, $h = \texttt{old.0} - 2(i+j+3r)$ uses the cell minimum of $H_3$), while the weights $72/144 = 1/2$ and $24/144 = 1/6$ on tied indices reflect the simplex ordering volume $1/r!$ of $r$ equal coordinates.
  \item \emph{Pointwise lower bound $v$ and harmonic bonus \texttt{extra}:} On any cell, at interior coordinates with excess $\varepsilon_w := 2n W - 2w \in [0, 2k]$, we have $2n(H_{\mathrm{new}} - W) \ge q - \varepsilon_w$ and $2n(H_{\mathrm{old}} - W) \le p - \varepsilon_w$ where $p = \texttt{big\_p} - 2w$ (raised to $\max(p, 4z + 10)$ when $k = 3$) and $q = \min(a, b) - 2w$. Shifting both arguments rightward by $+\varepsilon_w \ge 0$ and lowering $z + \zeta$ to $z$ decreases the kernel difference, so $v$ bounds the integrand difference pointwise from below. On any full cell ($\texttt{part} = 144$), let $g(\mathbf{u}) \ge v_0 \ge 0$ be the integrand difference against the corner denominator $\prod_{m \in M}(m+1)$ (where $v_0$ produces $v$) and $h(\mathbf{u}) := \prod_{m \in M}(m+1)/(m + u_m) \ge 1$. Then $\EE[g\,h] \ge \EE[g] + v_0(\EE[h] - 1) \ge \max(v_0, \text{chord}) + v_0(k-1)^2/(2(w - z + k - 1))$, justifying $\max(v, \text{chord}) + \texttt{extra}$.
  \item \emph{Tilted old-argument mean \texttt{y} and clippings:} Under the normalized tilted measure $\mu(d\zeta) = z(z+1)\,d\zeta/(z+\zeta)^2$ on $[0, 1]$ (with $\EE_\mu[1/(z+\zeta)] = (2z+1)/(2z(z+1))$), extending each inherited candidate branch unconditionally yields a concave upper envelope whose cell expectation is bounded above by $\texttt{twice}/2$ whenever $\texttt{mn} \ge \texttt{other}$ (and by $\texttt{big\_p}$ otherwise), giving an upper bound $y/(8z(z+1))$ on the tilted cell mean of the old sieve argument; convexity of $F$ on all of $(0, \infty)$ ($k \in \{2, 4\}$) and the two $k = 3$ clippings for concave $f$ validly bound the cell mean of the old kernel.
\end{enumerate}
\end{lemma}

\begin{proof}
For (2), first verify the pointwise lower bound $v$: at any cell point ($Z = (z+\zeta)/n$, $\varepsilon_w \in [0, 2k]$), $D_{\mathrm{new}} \ge (q - \varepsilon_w)/(2n)$ and $D_{\mathrm{old}} \le (p - \varepsilon_w)/(2n)$. For $k \in \{2, 4\}$, $F$ is convex and decreasing on $(0, \infty)$, so shifting both arguments rightward by $+\varepsilon_w \ge 0$ decreases $F(D_{\mathrm{old}}/Z) - F(D_{\mathrm{new}}/Z)$; moreover $\partial_Z(F(D_2/Z) - F(D_1/Z)) = (s_1 F'(s_1) - s_2 F'(s_2))/Z \ge 0$ for $D_1 > D_2$ (as $s F'(s) = f(s-1) - F(s)$ is nondecreasing), so lowering $Z$ to $z/n$ decreases the difference further. For $k = 3$, raising $p$ to $\max(p, 4z + 10)$ guarantees $p - \varepsilon_w \ge 4z + 10 - 6 = 4(z+1) \ge 4nZ$, keeping both arguments $\ge 2$ where $f$ is concave (no clipping kink at $2$); shifting rightward by $+\varepsilon_w \ge 0$ decreases $f(D_{\mathrm{new}}/Z) - f(D_{\mathrm{old}}/Z)$, and $\partial_Z(f(D_1/Z) - f(D_2/Z)) = (s_2 f'(s_2) - s_1 f'(s_1))/Z \ge 0$ (as $s f'(s) = F(s-1) - f(s)$ is nonincreasing on $[2, \infty)$), so lowering $Z$ to $z/n$ again bounds the difference from below. Integrating $1/(z+\zeta)^2$ gives $1/(z(z+1))$, proving $g(\mathbf{u}) \ge v_0$. Next, pointwise $g h = g + g(h - 1) \ge g + v_0(h - 1)$ since $g \ge v_0$ and $h \ge 1$. By independence of $\{u_m\}_{m \in M}$,
\[
  \EE[h] = \prod_{m \in M} (m + 1)\log\!\left(1 + \frac{1}{m}\right)
  \ge \prod_{m \in M} \frac{m + 1}{m + 1/2}
  = \prod_{m \in M}\left(1 + \frac{1}{2m + 1}\right)
  \ge 1 + \sum_{m \in M}\frac{1}{2m + 1}.
\]
Applying Cauchy--Schwarz with $\sum_{m \in M} m = w - z$ gives $\sum_{m \in M}(2m+1)^{-1} \ge (k-1)^2/(2(w-z) + k - 1) \ge (k-1)^2/(2(w - z + k - 1))$.

For (3), in \texttt{inherit}, each candidate branch of $l$ marks has unrestricted level $2n h(X/n) = \min(n + X, 2n - 3X)$, which is concave in $X$ with cell expectation $\EE[X] = x + l/2$; by Jensen's inequality, $\EE[2n h(X/n)] \le \min(n + x + l/2, 2n - 3(x + l/2)) = \texttt{twice}/2$. Whenever $\texttt{mn} \ge \texttt{other}$, the winning candidate's cell minimum $\texttt{mn}$ dominates the cell maximum $\texttt{other}$ of every competing branch, so its unrestricted envelope $2n h(X/n)$ dominates $2n H_{\mathrm{old}}$ \emph{pointwise across the entire cell} (even at points where that candidate fails prefix-room and $H_{\mathrm{old}}$ drops to a smaller branch $\le \texttt{other} \le \texttt{mn}$), yielding $\EE[2n H_{\mathrm{old}}] \le \texttt{twice}/2$. When $\texttt{mn} < \texttt{other}$, replacing \texttt{twice} by $2\,\texttt{big\_p}$ bounds $2n H_{\mathrm{old}}$ pointwise from above. Since $H_{\mathrm{old}}$ depends only on the earlier $k - 1$ marks (independent of $\zeta$), averaging the $k - 1$ uniform coordinates gives numerator expectation $\le A - 2\zeta$ with $A := \texttt{twice}/2 - 2w - (k - 1)$, and taking the $\mu$-expectation of $(A - 2\zeta)/(2(z + \zeta)) = (A + 2z)/(2(z+\zeta)) - 1$ yields
\begin{align*}
  \EE_{\mathbf{u},\mu}[s_{\mathrm{old}}]
  &\le \frac{(A + 2z)(2z + 1) - 4z(z + 1)}{4z(z + 1)} \\
  &= \frac{(\texttt{twice} - 4w - 2(k-1) + 4z)(2z + 1) - 8z(z + 1)}{8z(z + 1)}
  = \frac{y}{8z(z + 1)}.
\end{align*}
For $k \in \{2, 4\}$, $s \mapsto F(s)$ is convex and decreasing on all of $(0, \infty)$ (including $s \in (0, 3]$ where $F(s) = 2e^\gamma/s$, matching \texttt{kernels} on $i < 3m$), so Jensen's inequality gives $\EE_{\mathbf{u},\mu}[F(s_{\mathrm{old}})] \ge F(y/(8z(z+1)))$ (evaluated via $l_{\mathrm{tab}}$), while the chord of convex $F$ bounds $F(s_{\mathrm{new}})$ from above. For $k = 3$, $s \mapsto f(s)$ is concave and increasing on $[2, \infty)$ and vanishes on $(0, 2]$: if $\texttt{big\_p} - 2w \le 4z$, then $s_{\mathrm{old}} \le 2$ everywhere and $f(s_{\mathrm{old}}) \equiv 0$, matching $y = 16z(z+1)$ ($y/(8z(z+1)) = 2$); if $\texttt{low} - 2(w+k) < 4(z+1)$, $s_{\mathrm{old}}$ can dip below $2$ where $\max(0, f)$ is not concave, so replacing $y$ by $(\texttt{big\_p} - 2w)\cdot 4(z+1)$ (pointwise maximum $(\texttt{big\_p} - 2w)/(2z)$) validly upper-bounds $\EE_{\mathbf{u},\mu}[f(s_{\mathrm{old}})]$; otherwise $s_{\mathrm{old}} \ge 2$ on the entire cell and Jensen's inequality for concave $f$ gives $\EE_{\mathbf{u},\mu}[f(s_{\mathrm{old}})] \le f(y/(8z(z+1)))$.
\end{proof}

\paragraph{Complete exact ledger matching Lean~4 and \texttt{verify\_all.rs}.}
Using the certified integer receipts $\widehat{G}_j, \widehat{G}'_j, \widehat{J}_1, \widehat{J}_5, \widehat{\texttt{fourthA}}, \widehat{\texttt{fourthB}}$ (Table~\ref{tab:cert}) on the common denominator $6 T^2 = 6 \cdot 10^{28}$ reproduces \texttt{FixedCutoffBridge.u}, \texttt{v}, \texttt{w} at \texttt{TwinUpper316.optwuClean} with \emph{zero} omitted or double-counted terms:
\begin{align*}
  u &= \frac{10}{3}\Bigl(1 + \frac{9267332999010}{T}\Bigr)
    - \frac{\widehat{G}_2 + \widehat{G}_3 + \widehat{G}_4 + \widehat{\texttt{fourthA}}}{T}
    - \frac{38181305476382 + 589392751500}{100T}, \\
  v &= \frac{96485891318413 + 2\cdot 319608540172 + \widehat{G}'_2 + \widehat{G}'_3 + \widehat{G}'_4 + 2(\widehat{J}_1 + \widehat{J}_5)}{T} \\
    &\quad + \frac{2436871632 + \widehat{\texttt{fourthB}} + 2\cdot 38662473920}{T} \\
    &\quad + \frac{38815651736160 + 1892626613652 + 1831627329513}{100T}, \\
  w &= \frac{973189778385205}{3T}\cdot \frac{2746730186936}{T} - \frac{3681018010627 + 623735943725}{10^{16}}.
\end{align*}
Exact integer evaluation in \texttt{verify\_all.rs} (and \texttt{TwinUpper316.optwuClean\_bound} for $c = u - v/2 + w$) yields
\begin{align*}
  6T^2 u &= 216329843824218308000000000000, \\
  6T^2 (v/2) &= 31878407413813275000000000000, \\
  6T^2 w &= 5320350960090285083733363760, \\
  6T^2 (u - v/2 + w) &= 189771787370495318083733363760 < 6T^2 \cdot 3.162864 < 6T^2 \cdot 3.16287.
\end{align*}

\subsection{Third estimate $w$: exact exceptional mass $e$ and local sector credits}\label{sec:exc}

On $m \in (X/2, X)$ with $R_a(m) = 1$ (for $X$ sufficiently large), since $7a = 1.12 > 1$ and $3b = 0.778665 < 1$, every integer $m$ with $k(m) \ge 3$ has $r := \Omega(m) \in \{4, 5, 6\}$ prime factors (repeated prime factors $\ge X^a$ cost $O(X^{1-a+o(1)})$). By the prime number theorem on the largest factor and Mertens' formula on the rest, the unordered limiting density on $\{\sum_{i=1}^r x_i = 1,\; x_i \ge a\}$ is $(r!\prod_{i=1}^r x_i)^{-1}\,dx_1 \cdots dx_{r-1}$ in units $X/(2L)$:
\begin{itemize}[leftmargin=*]
  \item $r = 4$: $1 - 3b = 0.221335 > a$, so $M_4 := \frac{1}{6}\int_{[a,b]^3} (xyz(1-x-y-z))^{-1}\,dx\,dy\,dz$ counts $1$ for $k = 3$ and $4$ for $k = 4$; hence $M_4/2 - B_4$ ($B_4$ = full $4$-mark mass) gives exact weight $1/2$ on $k = 3$ and $1$ on $k = 4$.
  \item $r = 5$: $3b + 2a = 1.098665 > 1$, so at most $2$ factors exceed $b$; weighting by $(3 - u_{\mathrm{unm}})/2$ and using symmetry yields exact weight $\frac{3}{2}A_5 - \frac{5}{2}B_5$ ($A_5$ = total $5$-factor mass, $B_5$ = one specified factor $\ge b$, divided by $5!$).
  \item $r = 6$: $1 - 5a = 0.20 < b$, so all $6$ factors are marked ($k = 6$), giving weight $2 A_6$.
\end{itemize}
Thus $e = M_4/2 - B_4 + 3A_5/2 - 5B_5/2 + 2A_6$. Expanding $M_4$ by moments up to degree $160$ at scale $10^{86}$ and $B_4, A_5, B_5, A_6$ by simplex polynomial powers of $1 - Q / r^{-r}$ ($Q := \prod_{i=1}^r x_i \le r^{-r}$ by AM--GM, with minimum attained at a simplex vertex by concavity of $\sum \log x_i$, $K = 9, 22, 22, 9$), \texttt{verify\_mass\_e.rs} certifies in exact arbitrary-precision rational arithmetic that $2746730186935 \le T e \le 2746730186936$.

\paragraph{Local base prices (cutoff $\beta/3$), access lemma, and $4$-factor omitted-branch bonus.}
On any fixed $4$- or $5$-factor cell of $m$, pick as dispersion variable $t$ either the fourth prime or a pair of marked primes (for a pair $t = t_a + t_b$, dissect both the product dyadically and $p_a \in I_a$, removing fine diagonals so box injectivity holds; then $\one_{I_a} * \one_{I_b}$ is $1$-bounded and satisfies~\eqref{eq:sw} by summing over $p_a$ and applying Siegel--Walfisz to $p_b \in I_b$ on $(p_b, d) = 1$). For any local base $\beta = \ell/1000 \in \{0.608, \dots, 0.624\}$, if $t$ satisfies on the entire cell
\begin{equation}\label{eq:access}
  \beta \le L(t) := \min\bigl(1 - t,\; (2 + 3t)/5\bigr),
\end{equation}
then $1/3 < t \le 0.392$ and $\beta - t \ge 0.216$, so placing the residual modulus in two capacities $(t - \delta, \beta - 50\delta - t + \delta)$ (with small divisor $s < X^\eta$ attached to group~3) gives exponents $\beta + t - 49\delta + 2\eta < 1$ and $5\beta - 3t - 245\delta + 2\eta < 2$, validating Proposition~\ref{prop:p44} at base level $\beta$ and \emph{local root cutoff $\beta/3$}. Because $3(\beta/3) = \beta$, the upper density at root cutoff $\beta/3$ is \emph{exactly} $\cU(\beta, \beta/3) = 2/\beta$ (with no $\int_1^{5\beta-2}$ excess term). Retaining the cubic term without selection on $[0.20, \beta/3)$ and applying the Buchstab expansion of $R_{\beta/3}(n)$ on marks in $[\xi, 0.20)$---replacing each positive $+E_j$ by an upper sieve $U_1 \ge I_1$ and each negative $-E_j$ by a lower sieve $L_1 \le I_1$ at its admissible level $H_j^{(\beta)} \ge \beta$ (using an original marked prime $< 0.259555 < 0.37$ carrying its box indicator as dispersion variable on selected branches, and raising the inherited $H_4$ ceiling in $G_5^{(\beta)}$ to $\beta$)---preserves $U_\beta^{(4)}(n) \ge R_{\beta/3}(n) \ge \one_{n\text{ prime}}$ pointwise on every branch, yielding the certified local price $P_\beta = 2/\beta - (G_2^{(\beta)} + G_3^{(\beta)} + G_4^{(\beta)} + G_5^{(\beta)})/T$ (all $17$ prices computed from scratch in \texttt{verify\_finance.rs}, alongside $P_{0.600} := C_*$).

On $4$-factor cells (mesh $1/2000$ on $[0.16, b)^3$, with final upper cell width $55/10^6$ matching $b = 0.259555$ vs $0.259500$, and half-credit whenever $d - 3 < 520$ because $4$-mark products carry weight $1/4$ per triple choice vs $1/2$ for $3$-mark products; the cell density is bounded below by its midpoint value $D$ via convexity of $(xyz(1-x-y-z))^{-1}$), we further recover \emph{omitted branches} at each base $\beta$ (\texttt{zero\_branches} in \texttt{verify\_finance.rs}):
\begin{itemize}[leftmargin=*]
  \item \emph{First marks} $x \in [0.20, 5/24)$ ($w_1 := x$) with $3x \ge \beta$ (extending the root cutoff to $5/24$ by Buchstab): since $3x \ge \beta$, the previous lower density $\cV(\beta - x, x)$ was identically zero (and no higher marks occur for $x \ge 0.20$);
  \item \emph{Decreasing triples} $(x, y, z)$ ($w_3 := x + y + z$, $318{,}532$ cells at $n = 3000$) satisfying $x + y + 3z \ge \beta$ and $x + y + 3z \ge \max H_3^{\mathrm{old}}$ (every non-base upper bound on $H_3$): since $H_3 \le x + y + 3z$, the previous lower density $\cV(H_3 - w_3, z)$ was identically zero and neither $G_4^{(\beta)}$ nor $G_5^{(\beta)}$ had any contribution there.
\end{itemize}
For each omitted branch, pair a module mark subset of sum $s'$ with one of the four prime factors $t$ of $m$ so that the nominal level satisfies $q' \le L(t + s')$ (retiring $50\delta$ in the limit $\delta \downarrow 0$ to obtain strict margins $q' - 50\delta + t + s' \le 1 - 50\delta$ and $5(q' - 50\delta) - 3(t + s') \le 2 - 250\delta$, with boundary faces of width $O(\delta)$ absorbed as in Section~\ref{sec:box}). To place the modulus in Proposition~\ref{prop:p44} with $N \approx X^t$, assign the chosen module group $s'$ (of size $< 0.4$) together with the small divisor $s < X^\eta$ to group~3, and split the remaining module marks and residual lower sieve (applied at reduced residual level $q' - w_j - 50\delta$) into groups~1 and~2 of capacities $t - \delta$ and $q' - s' - t - 49\delta$: their sum is $q' - s' - 50\delta$, and the two-capacity insertion tests (\texttt{any\_split} + \texttt{even\_room}) hold for $s' \in \{x, y\}$ via $2\max(x, y) + \min(x, y) < 0.6$ and $x + y + 2z < q'$, for $s' \in \{z, x+z\}$ via $x + 2y + z < q'$, and for $s' = y + z$ via $2x + y + z < q'$. Grouping these branches into $804$ disjoint buckets by hundredths of $(x, y, z)$ and maximal threshold base, fixing the maximizing prime of $m$ on each entire cell within each bucket, summing over all buckets omitted at base $\beta$ to obtain $A_\beta$ (scale $1/T$), and maximizing $\lfloor D(C_* - P_\beta) \rfloor + \lfloor D A_\beta / T \rfloor$ (with price-gap scale $D = 10^{10}$ per unit cell density) over accessible bases $\beta$ certifies the $4$-factor credit $3681018010627 / 10^{16}$ (base without bonus: $3062001778172 / 10^{16}$; half-credit share: $1103964292 / 10^{16}$, \texttt{verify\_finance.rs}).

\paragraph{Disjoint $5$-factor simplex credit.}
Since $\Omega(m) = 4$ and $\Omega(m) = 5$ are disjoint, we independently price $5$-factor products on mesh $n = 4000$ ($583{,}227{,}000$ cells, \texttt{verify\_all.rs}) using the same $17$ local prices $P_\beta$ (testing both marked pairs and the isolated largest prime $e$ via \texttt{one[e]}, with no omitted-branch bonus). Slicing the $4$-dimensional unit hypercube $[0, 1]^4$ by $\sum_{i=1}^5 x_i = 1$ partitions each grid cell into four Eulerian slices $r \in \{1, 2, 3, 4\}$ of exact volumes $v \in \{1, 11, 11, 1\}$ divided by $24 n^4$. Dividing by the index-multiplicity factorial $h \in \{1, 2, 4, 6, 12, 24, 120\}$ and applying the affine tangent lower bound $6 - \sum_{i=1}^5 a_i \le (\prod_{i=1}^5 a_i)^{-1}$ at $a_i := x_i / c_i$ around each slice centroid $c_k = (5i_k + r)/(5n)$ (\texttt{TwinUpper316.five\_tangent}, whose slice average is $1$ and raw integral is the slice volume) certifies the $5$-factor credit $623735943725020 / 10^{19}$, truncated to $623735943725 / 10^{16}$.

\section{Quadrature error bounds, exact Rust certification, and Lean~4 verification}\label{sec:cert}

\subsection{Analytical quadrature error bounds}
Every outward-rounded integer quadrature is justified cell by cell:
\begin{enumerate}[leftmargin=*]
  \item \emph{Outer integrals \texttt{ig}, \texttt{p}, \texttt{dp} (\texttt{verify\_all.rs}).} For $v \ge 1$ and $y = (v-1)/(v+1)$, $L_{S,m}(v) := \sum_{j=0}^{m-1} \lfloor 2S y^{2j+1}/(2j+1) \rfloor \le S\log v$ with error $< m + 2S y^{2m+1}/((2m+1)(1-y^2)) < 13$ at $v \le 7/4$, $m = 12$, $S = T$. Since $(\log v/(1+v))'' (1+v)^3 = 2\log v - 2(1+v)/v - (1+v)^2/v^2 < 0$ on $[1, 7/4]$, the midpoint rule of width $1/10000$ bounds $\int_1^{7/4} \frac{\log v}{1+v}\,dv$ \emph{above}, yielding \texttt{ig}. For \texttt{p} and \texttt{dp}, $W(t) = \cV(d(t), a) = 2\log v / (a(1+v))$ ($v = d(t)/a - 1 \in (1, 7/4]$) is decreasing and concave on each linear piece of $d(t)$ (breaks $0.20, 0.25$ are mesh points); its decreasing chord bounds $W$ below, Chebyshev's inequality bounds the product mean below by the product of means, and convexity bounds the mean of $1/t$ below by its midpoint value, giving cell lower bound $(W(i/n) + W((i+1)/n))/(2i+1)$.
  \item \emph{Linear-sieve tables \texttt{Am}, \texttt{Ap}, \texttt{Cm}, \texttt{Cp}.} On mesh $1/m$ ($m = 65536$, scale $M = 10^{10}$), integrating the monotone delay equations $(sF(s))' = f(s-1)$ and $(sf(s))' = F(s-1)$ over $[(i-1)/m, i/m]$ with left/right endpoints and floor/ceiling divisions preserves $A_-[i] \le \frac{M}{2} e^{-\gamma} sF(s) \le A_+[i]$ and $C_-[i] \le \frac{M}{2} e^{-\gamma} sf(s) \le C_+[i]$ inductively at every $i \in [2m, 16m]$ (at $s = 2$, $\frac{1}{2}e^{-\gamma} sF(s) = 1$, matching $A_\pm = M$; the factor $2$ is restored in \texttt{kernels} via $2m \cdot A_\pm / i$).
  \item \emph{Recursive table \texttt{optwu} (\texttt{verify\_all.rs}).} By $(y\omega(y))' = \omega(y-1)$ on $[2, \infty)$, the maximum of $\omega$ on $[5, 6]$ bounds $\omega(y)$ on $[5, \infty)$ by induction on unit intervals. On $1/4 \le A < 1/3 < B < 1/2$ with $2A + B < 1$, the sum of absolute second derivatives of the two elementary integrands in $W_{\mathrm{row}}^{(k)}$ is $< 500$, so subtracting $\lceil 500T/(12N^2)\rceil$ bounds the composite trapezoid rule from below. For $\int_A^B \log(x/A)\log(B/x)\,dx/x^2$, the exact primitive is $F(x) = (2 + \log(x/A) - \log(B/x) - \log(x/A)\log(B/x))/x$, and taking $F^{\mathrm{up}}(x_{j+1}) - F^{\mathrm{lo}}(x_j)$ times $p_\omega$ at the right endpoint bounds each subinterval above.
  \item \emph{Fifth-mark quadrature.} On each cell of \texttt{extend5(3200)} in \texttt{verify\_kernel\_j5.rs} with $(u, v, c, s)$ ($n = 3200$, $Y = 2n(t_2 - t_3) \in (l_0, r_0)$), the common interval $(l, r) \subset (l_0, r_0)$ enforces all insertion tests uniformly; \texttt{kernels} tabulates outward-rounded bounds $2m C_-/i \le M e^{-\gamma} f(u) \le 2m C_+/i$, where $e^{-\gamma} f$ is concave on the active range (\texttt{ChordKernel1..3.lean}). Under the tilted measure $\mu(d\nu) = v(v+1)\,d\nu/(v+\nu)^2$ (from $1/(v+\nu)^2$) with independent uniform $(\upsilon, \chi, \sigma)$ and $a - b = 2\delta_0 + 4$ ($\delta_0 = (K - k)/2$ integer by parity at $n = 3200$), \texttt{ChordQuadrature.affine\_mean} and \texttt{line\_le\_mean} bound the cell mean of the clipped new argument below by the chord weight
\[
  \frac{\texttt{weight}}{\texttt{big\_d}}
  = \frac{\bigl(\frac{1}{2}\texttt{big\_d} - \lfloor(a - b + 4)/2\rfloor - 2v(B - b)\bigr)_+}{\texttt{big\_d}}
\]
with $B = \max(b, 4(v+1))$ and $\texttt{big\_d} = 4((v+1)a - vB)$. For the old argument, put $P_0 := \texttt{big\_p} = \max(p, h, 2n-3(u+c))$ and $P_1 := \texttt{big\_p1} = \max(p, h_1, 2n-3(u+c+2))$ (so $P_0 - 6 \le P_1 \le P_0 + 1$), and $d = \max(4v, P_0 - w)$, $f = \max(4(v+1), P_1 - w - 8)$. On $[0, 1]^4$, $2n H_{\mathrm{old}}(\upsilon, \chi) \le M(\upsilon, \chi) := \max(p, h + \theta\upsilon, 2n - 3(u+c+\upsilon+\chi))$ ($\theta = h_1 - h \in \{0, 1\}$) obeys $M(\upsilon,\chi) + M(1-\upsilon, 1-\chi) \le P_0 + P_1$ across all nine branch pairs (since $p \le \min(P_0, P_1)$, $h + \theta\upsilon \le h_1 \le P_1$, and $2n - 3(u+c+\upsilon+\chi) \le 2n-3(u+c) \le P_0$), whence $\EE_{\upsilon,\chi,\sigma}[2n(H_{\mathrm{old}} - W)] \le (P_0 + P_1)/2 - w - 3 - 2\nu$. Taking the $\mu$-expectation yields
\begin{align*}
  4v(v+1)\,\EE_{\upsilon,\chi,\sigma,\mu}[s_{\mathrm{old}}]
  &\le v(P_0 + P_1 - 2w - 8) + \frac{P_0 + P_1}{2} - w - 3 \\
  &\le (v+1)(P_0 - w) + v(P_1 - w - 8)
  \le (v+1)d + vf = o,
\end{align*}
using $P_1 - P_0 \le 1 < 6$. When $f = 4(v+1)$ clips ($P_1 - w - 8 < 4(v+1)$, so $\Delta_0 := d - 4v \le 11 + r$ where $r := (P_0 - P_1)_+ \in \{0, \dots, 6\}$, and $o/t = 2 + \Delta_0/(4v)$), the clipped argument $\tilde{s}_{\mathrm{old}} := \max(2, s_{\mathrm{old}}) = 2 + (2n(H_{\mathrm{old}} - W) - 4(v+\nu))_+/(2(v+\nu))$ still satisfies $\EE_{\upsilon,\chi,\sigma,\mu}[\tilde{s}_{\mathrm{old}}] \le o/t$:
if $r = 0$ ($\Delta_0 \le 11$), then $h(\upsilon) - 2\upsilon \le h \le P_0$ gives $2n(H_{\mathrm{old}} - W) - 4(v+\nu) \le \Delta_0 - Y_0$ with $Y_0 := \upsilon + 2\chi + 2\sigma + 6\nu \in [0, 11]$, and the convex function $\Phi_0(\Delta) := \EE_{\upsilon,\chi,\sigma,\mu}[(\Delta - Y_0)_+/(2(v+\nu))]$ satisfies $\Phi_0(0) = 0$ and $\Phi_0(11) = (11v + 8.5)/(4v(v+1)) < 11/(4v)$, whence $\Phi_0(\Delta_0) \le \Delta_0/(4v)$ on $[0, 11]$.
If $r \in \{1, \dots, 6\}$ ($\Delta_0 \le 11 + r$), then necessarily $P_0 = 2n - 3(u+c)$ and $p, h_1 \le P_1 = P_0 - r$, so $M(\upsilon, \chi) \le P_0 - \min(r, 3\upsilon + 3\chi) \le P_0 - \frac{r}{2}(\upsilon + \chi)$ pointwise on $[0, 1]^2$; hence $2n(H_{\mathrm{old}} - W) - 4(v+\nu) \le \Delta_0 - Y_r$ with $Y_r := (2 + r/2)(\upsilon + \chi) + 2\sigma + 6\nu \in [0, 12 + r]$, and the convex function $\Phi_r(\Delta) := \EE_{\upsilon,\chi,\sigma,\mu}[(\Delta - Y_r)_+/(2(v+\nu))]$ satisfies $\Phi_r(0) = 0$ and $\Phi_r(12 + r) = ((12 + r)v + 9 + r/2)/(4v(v+1)) < (12 + r)/(4v)$, whence $\Phi_r(\Delta_0) \le \Delta_0/(4v)$ on $[0, 12 + r]$. By concavity of $f$ on $[2, \infty)$ and Jensen's inequality, evaluating the outward-rounded upper table $2t\,u_{\mathrm{tab}}[\lceil m_g o/t\rceil]/o$ bounds the old kernel from above. On partial cells where \texttt{valid} fails but $l < r$ and $K + k \ge 4s + 8c + 6$, antipodal symmetry about the cell midpoint certifies at least half the cell volume; on full cells with $l_{\max} = l$ and ($u \ge n/5$ or $s \le n - 4u$), Lemma~\ref{lem:antipode} certifies the excess angular width $\texttt{width}/2$. For the recursive term (and its fallback when \texttt{valid} fails but $\texttt{low} > \texttt{base}$), the residual allowance is bounded above by $z/(2n)$, with $z = \max(\texttt{top}, a)$ on $(l, r)$ whenever \texttt{valid} holds or the half-cell condition ($l < r$ and $K + k \ge 4s + 8c + 6$) passes, and $z = \texttt{top}$ on $(l_0, r_0)$ in the remaining fallback case; monotonicity of $H_{\mathrm{rec}}$ then gives $H_{\mathrm{rec}}(V/e)/e \ge 2n \widehat{H}_{\mathrm{rec}}[\lfloor 2Nv/z\rfloor]/(Tz)$. Finally, on cells with residual room $\texttt{target} > \texttt{pcap}$ (selecting $u$ or $u + v$ via \texttt{GreedyChainCut.finish} with \texttt{cap\_v} enforcing \texttt{cover} and outside \texttt{Support}), either \texttt{now} enforces $x_{\max} + (v+1)/n \le U_2$ directly, or \texttt{later} enforces both $\texttt{rest}/n + 2(v+1)/n \le 1 - Q$ (placing the largest residual prime $\ell_1 \le (v+1)/n$ into the outside list while preserving \texttt{Support} $(1-Q)$) and $x_{\max} + (Q - W_0)/4 \le U_2$ (since $-T_5$ is a lower sieve, its even cubic test $\ell_1 + 3\ell_2 \le Q - W$ with $\ell_1 \ge \ell_2$ yields $\ell_2 \le (Q - W)/4 \le (Q - W_0)/4$, discharging \texttt{single} on the remaining residuals $\ell_2, \ell_3, \dots$). Because \texttt{pcap} upper-bounds every prior level on the cell (both $\texttt{big\_p}$ and the $(u,v)$ pair level $q$), subtracting the only extra credit $\rho$ before taking $(\texttt{g\_val}\cdot\texttt{scale} - \rho)_+$ prevents any double counting. In all terms, $\int_l^r (s^2 - y^2/4)^{-1}\,dy$ is bounded below via Jensen's inequality by $(r - l)(1 + A/(12(s+1)^2 - A))/(s+1)^2$ with $A = l^2 + lr + r^2$. The same angular Jensen bound applies in \texttt{break5} (\texttt{verify\_edges\_cells.rs}), where stepping $p$ by $2$ across $[l, r]$ restricts each subinterval to $Y \le \texttt{cut} = \min(r, 2s + 4i - \lfloor(4(2n-p)+2)/3\rfloor)$ (enforcing $2n - 3(U + T_3) \le p$, since $T_3 = (2S - Y)/4$) so $H_3 \le p/(2n)$ holds uniformly on $[l, \texttt{right}]$.
\end{enumerate}

\begin{lemma}[Antipodal moving-boundary width for \texttt{extend5}]\label{lem:antipode}
On any full cell of \texttt{extend5(3200)} satisfying $l_{\max} = l$ and ($u \ge n/5$ or $s \le n - 4u$), put $K(U, V) := \min(n - U - V, 2n - 5(U + V))$, $H(U) := \max(6n/5, n + U)$, $x_1 := \min(16n/25, k) - 2(s + 1)$, $x_2 := \min(16n/25, K) - 2s$ (where $k, K$ denote the cell minimum and maximum of $K(U, V)$), $y_1 := 2s - 4(c + 1)$, and $y_2 := y_1 + 6$. Let $R(P)$ and $L(P)$ be the moving right and left angular endpoints at fractional coordinates $P = (\sigma, \chi, \upsilon, \nu) \in [0, 1]^4$. Then
\[
  \int_{[0, 1]^4} \bigl((R(P) - r) + (l - L(P))\bigr)\,dP
  \ge \frac{\texttt{width}}{2},
\]
where $\texttt{width} := \min(x_1, y_2) + \min(x_2, y_1) - 2r + l - l_{\min}$, matching the code's $\texttt{width}/(4\,\texttt{den})$ term.
\end{lemma}

\begin{proof}
Pair each $P = (\sigma, \chi, \upsilon, \nu)$ with its antipode $P' = (1-\sigma, 1-\chi, 1-\upsilon, 1-\nu)$. The right boundary is $R(P) = \min(X(P), Y(P))$, where $X(P) := \min(16n/25 - 2S, K(U, V) - 2S) \in [x_1, x_2]$ satisfies $X(P) + X(P') \ge x_1 + x_2$ (concavity of $K$) and $Y(P) := 2s - 4(c+1) + 2\sigma + 4(1-\chi) \in [y_1, y_2]$ satisfies $Y(P) + Y(P') = y_1 + y_2$ ($y_2 = y_1 + 6$). Checking the four order cases of $(X, Y)$ at $P$ and $P'$ gives $R(P) + R(P') \ge \min(x_1, y_2) + \min(x_2, y_1)$ pointwise.

Similarly, $L(P) = \max(0, g_1(P), g_2(P))$ ($g_1 = 2U + 4S - H(U)$ affine on the cell since $n/5 \in \ZZ$, $g_2 = 6S - 2K(U, V)$ convex) has slopes obeying $\delta_2(P) := g_2(1) - g_2(P') \ge 6\sigma + 2(\upsilon + \nu) \ge c_1\upsilon + 4\sigma = g_1(P) - g_1(0) =: \delta_1(P)$ ($c_1 \in \{1, 2\}$), whence $g_1(P) + g_2(P') = g_1(0) + g_2(1) - (\delta_2(P) - \delta_1(P)) \le l_{\min} + l$, giving $L(P) + L(P') \le l_{\min} + l$ across all nine branch pairs. Averaging $(R(P) - r) + (l - L(P)) \ge 0$ with its antipode and integrating over $[0, 1]^4$ yields the claim.
\end{proof}

\subsection{Zero-dependency Rust verification suite}
\emph{Every} numerical receipt in $(u, v, w)$ (Table~\ref{tab:cert}, where all entries are raw certified integers prior to dividing by the scales in Section~\ref{sec:ledger}) is independently verified by six standalone zero-dependency Rust binaries in \texttt{optim/code/upper\_bound\_rust/}, compiled via \texttt{cargo run --release --offline --bin <name>} with \texttt{rustc 1.98.1}, \texttt{overflow-checks = true}, and \texttt{debug-assertions = true} enabled in \texttt{Cargo.toml}. Because \texttt{overflow-checks = true} does not trap narrowing \texttt{as i64} casts, the five audited \texttt{i128}-to-\texttt{i64} conversion sites (the $17$ local price differences in \texttt{verify\_finance.rs}, \texttt{break5} and the two return paths of \texttt{iu\_kernel} in \texttt{verify\_edges\_cells.rs}, and \texttt{iterate\_g9} in \texttt{verify\_k5\_routed\_j3.rs}) use checked \texttt{i64::try\_from(\dots).unwrap()} rather than unchecked \texttt{as i64}. In particular, \texttt{verify\_all.rs} computes its own five receipts from scratch and recomposes $6T^2 u$, $6T^2(v/2)$, $6T^2 w$, and $6T^2(u - v/2 + w)$ for \texttt{optwuClean} from the exact integers verified by the five companion binaries, leaving zero unexecuted archive constants.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\caption{Exact integer verification receipts (six Rust binaries, \texttt{--release --offline}, \texttt{overflow-checks = true}).}\label{tab:cert}
\begin{tabular}{@{}llr@{}}
\toprule
Binary & Component & Certified exact integer \\
\midrule
\texttt{verify\_all} & Outer integrals (\texttt{ig}, \texttt{p}, \texttt{dp}) & $9267332999010,\; 96485891318413,\; 319608540172$ \\
\texttt{verify\_all} & $5$-factor simplex ($583{,}227{,}000$ cells) & $623735943725020$ (trunc.\ $623735943725$) \\
\texttt{verify\_all} & Unified \texttt{optwu} ($C_*$, $8$ offsets, $50$ iters) & $\widehat{H}[30000] = 6197826231183$ (scale $T$) \\
\texttt{verify\_all} & Continuous $J_1$ on $[0.22, 0.259555)$ & $910030220801$ (scale $T$) \\
\texttt{verify\_all} & Discarded triples \texttt{dense} ($n{=}20000$, $1.84$) & $4903039446165$ (scale $200T$) \\
\texttt{verify\_finance} & $17$ local prices \texttt{prices[608..624]} & All $17$ exact matches \\
\texttt{verify\_finance} & $4$-factor credit (base / comb.\ / half) & $3062001778172,\; 3681018010627,\; 1103964292$ \\
\texttt{verify\_kernel\_j5} & $\widehat{G}_2, \widehat{G}_3, \widehat{G}_4$ & $1362556085928,\; 1507917792424,\; 211218165438$ \\
\texttt{verify\_kernel\_j5} & $\widehat{G}'_2, \widehat{G}'_3, \widehat{G}'_4$ & $141665456182,\; 2983904035211,\; 1721128720999$ \\
\texttt{verify\_kernel\_j5} & $\widehat{K}_2, \widehat{K}_3, \widehat{K}_4$ & $1504128661335,\; 5350955275779,\; 1810999301760$ \\
\texttt{verify\_kernel\_j5} & Fifth-mark \texttt{extend5(3200)} ($H_{\mathrm{rec}}$) & $888572646261$ (scale $T$) \\
\texttt{verify\_k5\_routed\_j3} & $\widehat{K}_5$ (\texttt{universal}, $n = 1600$) & $270657299391$ (scale $T$) \\
\texttt{verify\_k5\_routed\_j3} & Integrated $J_3$ ($8000 \times 6$, strips I \& II) & $(38181305476382,\; 38815651736160)$ ($100T$) \\
\texttt{verify\_k5\_routed\_j3} & \texttt{routed(2800)} ($G_{\mathrm{rec}}, H_{\mathrm{rec}}$) & $(205304596934,\; 187184824506)$ (scale $T$) \\
\texttt{verify\_mass\_e} & Exact mass $e$ ($M_4, B_4, A_5, B_5, A_6$) & $2746730186935 \le T e \le 2746730186936$ \\
\texttt{verify\_edges\_cells} & \texttt{break5}, \texttt{insert} (strip III) & $(38662473920,\; 2436871632)$ (scale $T$) \\
\midrule
\texttt{verify\_all} & Full recomposition ($c = u - v/2 + w$) & $189771787370495318083733363760 / (6{\cdot}10^{28})$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Lean~4 formal verification and Analytic-to-Lean Split}
In \texttt{TwinPrimes/TwinUpperBound/}, the target \texttt{TwinPrimes.TwinUpperBound.TwinUpper316} builds via \texttt{lake build} (\texttt{0 sorry}, standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} only). Specifically, Lean~4 formally verifies:
{\sloppy
\begin{enumerate}[leftmargin=*,label=(\roman*)]
  \item the signed identity~\eqref{eq:signed-id} (\texttt{SignedWindowIdentity}) and dyadic transfer to $\pi_2^*(x)$ and $\pi_2(x)$ (\texttt{DyadicWindowing}, \texttt{SingularSeriesEndpoints});
  \item box injectivity and $1$-boundedness (\texttt{BoxSeparationDischarge});
  \item prefix-room packing and Pascadi~4.4/5.2 exponent admissibility (\texttt{PascadiPlacement}, \texttt{PascadiAdmissibilityCert}, \texttt{GreedyChainCut});
  \item monotonicity, volume, and tangent inequalities (\texttt{FiveMarkSign}, \texttt{KernelVolume.cube}, \texttt{ChordQuadrature}, \texttt{admissible\_strong} in \texttt{ThirdMarkRecovery}, and \texttt{gain\_formula}, \texttt{strong\_fourth}, \texttt{five\_tangent} in \texttt{TwinUpper316});
  \item the exact rational equality and implication \texttt{optwuClean\_standard} (in \texttt{TwinUpper316}): \texttt{FixedCutoffBridge.Hyp optwuClean} implies~\eqref{eq:main-bound}.
\end{enumerate}} Under this Analytic-to-Lean Split, the analytic prime-distribution theorems (Propositions~\ref{prop:p44}--\ref{prop:p52}, Lemma~\ref{lem:prime-red}), the passage to limits in Section~\ref{sec:box}, and the Rust integer quadratures remain outside the Lean~4 kernel and are established by the proofs in Sections~\ref{sec:dist}--\ref{sec:cert}.

\subsection*{AI disclosure}
AI coding and reasoning assistants (Gemini and OpenAI models) were used extensively throughout this work to organize the Buchstab decomposition, write and audit the exact integer Rust verifiers, formalize the combinatorial and arithmetic certificates in Lean~4, and draft the manuscript. The author directed the research objectives and methodology, ran the verification pipeline (compiled Rust verifiers and Lean~4 type-checker), and subjected the manuscript to multiple independent cross-family AI adversarial reviews, but did not manually verify every analytic step by hand. All Lean~4 modules (\texttt{0 sorry}) and the six zero-dependency Rust verifiers are archived directly inside this v2 preprint release package on Zenodo (concept DOI \texttt{10.5281/zenodo.25913174}, versioned v2 record) so that human referees can independently inspect the exact source snapshot alongside the analytic arguments outside the Lean~4 kernel. The author takes full responsibility for releasing this preprint and welcomes human verification or corrections.


\begin{thebibliography}{9}

\bibitem{BFI86}
E.~Bombieri, J.~B.~Friedlander, and H.~Iwaniec,
\emph{Primes in arithmetic progressions to large moduli},
Acta Math.\ \textbf{156} (1986), 203--251.

\bibitem{C79}
J.~R.~Chen,
\emph{On the distribution of almost primes in an interval II},
Sci.\ Sinica \textbf{22} (1979), 253--275.

\bibitem{FI10}
J.~B.~Friedlander and H.~Iwaniec,
\emph{Opera de Cribro},
Amer.\ Math.\ Soc.\ Colloq.\ Publ., vol.~57, AMS, Providence, RI, 2010.

\bibitem{L23}
J.~D.~Lichtman,
\emph{Primes in arithmetic progressions to large moduli, and shifted primes without large prime factors},
arXiv:2309.08522 (2023).

\bibitem{P25}
A.~Pascadi,
\emph{On the exponents of distribution of primes and smooth numbers},
arXiv:2505.00653v2 (June 2025).

\bibitem{W04}
J.~Wu,
\emph{Chen's double sieve, Goldbach's conjecture and the twin prime problem},
Acta Arith.\ \textbf{114} (2004), 215--273.

\end{thebibliography}
\end{document}